\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Three-by-four-question Bell self-tests of every pure bipartite state}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Bell self-tests in finite and infinite dimension]{Three-by-four-question Bell self-tests of every pure bipartite state}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Every pure bipartite state, of finite or countably infinite Schmidt
rank, is self-tested by a single explicit Bell inequality with three
Alice questions and four Bob questions. Its answer alphabet has the
target's Schmidt rank. For finite targets we prove an explicit
square-root extraction bound. For the maximally entangled member of
this family, the worst error is
$\Theta(\min\{1,d\sqrt\varepsilon\})$, so the exponent and the
linear dimension dependence are both sharp. The same local
isometries can certify the two original question-zero POVMs
simultaneously, leaving the purifying system untouched.

If consecutive ratios
lie in $[\rho,q]\subset(0,1)$, its square-root estimate is independent
of rank, including infinite rank. For geometric targets the sharp
joint order, uniformly for $1/2\leq q<1$, is
$\Theta(\min\{1,\sqrt\varepsilon/(1-q)\})$. This gives a device-independent self-test of the two-mode squeezed vacuum at every positive squeezing. The countable-answer inequality answers question (ii) of Coladangelo and Stark. We characterize precisely when the countable path score is robust. The spectrum must contract uniformly over some fixed number of consecutive steps. For a binary tree score with four Alice questions and six Bob questions, robust joint extraction of the state and Alice's computational effects is equivalent to $\sum_{j\ge n}c_j^2=O(nc_n^2)$ as $n\to\infty$. This gives square-root robustness for every square-summable power law, for which the path score fails.

We compute the classical value and
prove the sharp geometric deficit law $\Theta_q(q^{2R})$ at local
dimension or Schmidt number $R$. The score also certifies private
outcomes and one-way distillable entanglement in both directions;
the infinite-target bounds use finite-output local channels and
require no energy or entropy assumption on the unknown state.
All results allow arbitrary spatial Hilbert spaces, mixed states
and original POVMs. The proofs use linear polar extraction,
unnormalized tilted-CHSH block certificates and exact local swaps.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

{\small\tableofcontents}

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.13\textwidth}@{}}
\toprule
\textbf{Target} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
All pure states & One inequality with three and four questions & \ref{thm:universal-square-root-self-test}, \ref{thm:every-countable-pure-self-test}\\
Countable spectra & Necessary and sufficient condition for path robustness & \ref{thm:path-criterion}\\
Tree score & Tail criterion and sharp power-law bounds & \ref{thm:tree-tail}, \ref{thm:binary-tree}\\
Squeezed vacuum & Sharp high-squeezing modulus and finite truncations & \ref{cor:squeeze}, \ref{cor:path-sharp-geometric-modulus}\\
Both measurements & Joint bounds on the original effects & \ref{thm:simultaneous-original-bob-measurement}\\
Geometric targets & Required dimension and distillation rates & \ref{prop:geometric-rank-deficit}, \ref{cor:geometric-infinite-distillation}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Introduction}

The measurement statistics of two separated quantum devices can
determine their shared state up to local isometries and an unused
auxiliary state. This is the state-certification meaning of
\emph{self-testing}. We construct one Bell inequality for every pure
bipartite target, including every countable Schmidt decomposition.
The construction uses three Alice questions and four Bob questions
throughout. Finite-rank targets admit square-root robustness, and a
uniform estimate extends to infinite targets whose consecutive
Schmidt ratios stay in a compact subinterval of $(0,1)$.

For a finite-rank target write
\[
 \psi_c=\sum_{j=0}^{d-1}c_j|jj\rangle,
 \qquad c_0\geq\cdots\geq c_{d-1}>0,
 \qquad\sum_jc_j^2=1,
 \qquad \rho=\min_{1\leq j<d}c_j/c_{j-1}.
\]
Only nonzero Schmidt coefficients are included. Rank-one targets
admit trivial local preparation, so the entangled targets below have
$d\geq2$.

\begin{maintheorem}[One Bell inequality for every finite-rank target]
\label{main:universal-bell}
For every such target there is an explicit linear Bell functional
$F_c$ in the $3\times4$ question scenario, with $d$ answers per party,
such that $F_c(p)\geq0$ for every quantum correlation and the ideal
target attains zero. Its coefficient array has absolute values at
most $14$, independently of $d$ and $c$.

Let $\psi$ be any purification of any spatial realization, with
arbitrary local POVMs. If $F_c(p)\leq\varepsilon$, there are local
isometries $W_A,W_B$ and a unit vector $\zeta$ for which
\[
 \|(W_A\otimes W_B\otimes I_E)\psi-\psi_c\otimes\zeta\|
       \leq10^4d\rho^{-8}\sqrt\varepsilon.
\]
The same bound holds for Alice's original computational-measurement
effect vectors, with ideal targets $c_j|jj\rangle\otimes\zeta$.
The local Hilbert spaces may be infinite dimensional. The exponent
$1/2$ is optimal for every entangled target in this mixed-state,
purification-preserving formulation.
\end{maintheorem}

The complete coefficient formula is
\eqref{eq:universal-cross-coefficient}--\eqref{eq:universal-bell-deficit}.
Theorem~\ref{thm:universal-square-root-self-test} proves the estimate,
and Proposition~\ref{prop:universal-square-root-sharpness} proves
optimality. The isometries depend on the measurement operators and
the target and leave the purifying system untouched. The numerical
constant is an explicit bound; the optimality assertion concerns the
error exponent.

\begin{maintheorem}[Countable spectra and rank-independent robustness]
\label{main:countable-uniform-bell}
For every nonincreasing positive sequence $(c_j)_{j\geq0}$ with
$\sum_jc_j^2=1$, the same construction gives a bounded-coefficient
Bell functional with three Alice questions, four Bob questions and
countably many answers. Its minimum is zero, attained on
$\psi_c=\sum_{j\geq0}c_j|jj\rangle$. Every spatial realization
attaining zero self-tests this state exactly, together with Alice's
original computational-measurement effect vectors.

If the target has finite or countably infinite Schmidt rank and
\[
 0<\rho\leq c_j/c_{j-1}\leq q<1,
\]
the state and effect-vector extraction errors are at most
\[
 \frac{3\cdot10^4}{\rho^8(1-q)}\sqrt{F_c(p)}.
\]
This constant is independent of Schmidt rank. The conclusion includes
arbitrary mixed states, local POVMs and an untouched purification.
The square-root exponent is optimal for every geometric target.
\end{maintheorem}

Theorems~\ref{thm:every-countable-pure-self-test} and
\ref{thm:uniform-finite-infinite-self-test} prove these statements.
The countable theorem uses a countable answer alphabet. Its exact
conclusion covers all positive square-summable Schmidt sequences;
the uniform quantitative estimate uses the displayed ratio bounds.
Every vector in a spatial bipartite Hilbert space has at most
countably many nonzero Schmidt coefficients, so the finite and
countable assertions together cover every pure bipartite target.

For the geometric state
\[
 \psi_q=\sqrt{1-q^2}\sum_{j\geq0}q^j|jj\rangle,
 \qquad 0<q<1,
\]
the constant is $C_q=3\cdot10^4q^{-8}(1-q)^{-1}$, and the same
bound holds for every normalized finite truncation.
Proposition~\ref{prop:geometric-rank-deficit} determines the sharp
order of the required Schmidt number and local dimension:
\[
 \inf_{\operatorname{SN}(\omega)\leq R}F_q
       =\Theta_q(q^{2R}),
 \qquad
 \inf_{\dim H_A,\dim H_B\leq R}F_q
       =\Theta_q(q^{2R}).
\]
Here $\operatorname{SN}$ denotes Schmidt number, extended to mixed
states by the closed convex hull of pure states of bounded Schmidt
rank. A normalized truncation gives the exact upper expression
\[
 \frac{4(1-q^2)q^{2R}}
 {\sqrt{1+6q^2+q^4}(1-q^{2R})}.
\]
In the number basis, the infinite target is the two-mode squeezed
vacuum with $q=\tanh r$ \cite[Eq.~(85)]{BraunsteinVanLoock2005}.
The unknown state and measurements need not be Gaussian.

\begin{corollary}[Device-independent certification of a two-mode squeezed vacuum]\label{cor:squeeze}
For any $r>0$ put $q=\tanh r$. In the number basis the three-by-four question test extracts the two-mode squeezed vacuum with vector error at most $C_q\sqrt\varepsilon$ at deficit $\varepsilon$. Its worst-case error for $q\ge1/2$ is of order
$\min(1,e^{2r}\sqrt\varepsilon)$. With just $R\ge2$ answers on each side, the test for the normalized truncation certifies the full target to error
\[
 C_q\sqrt\varepsilon+\sqrt{2-2\sqrt{1-q^{2R}}}
 \le C_q\sqrt\varepsilon+\sqrt2\,q^R.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{main:countable-uniform-bell} and Corollary~\ref{cor:path-sharp-geometric-modulus}, using $(1-q)^{-1}=(e^{2r}+1)/2$. Embed the extracted finite vector into the number basis. Its overlap with the full target is $\sqrt{1-q^{2R}}$. The triangle inequality gives the second claim, with the purification untouched.
\end{proof}

Solving the bounds on the deficit for $R$ shows that the least
Schmidt number and the least local dimension
at deficit at most $\varepsilon$ both equal
\[
 \frac{\log(1/\varepsilon)}{2\log(1/q)}+O_q(1)
 \qquad(\varepsilon\downarrow0).
\]
Corollary~\ref{cor:geometric-dimension-leading-term} gives explicit
integer upper and lower bounds, including the bounded additive error.

\subsection{Sharp robustness and the original measurements}

For the maximally entangled target $\Phi_d$, let
$\omega_d(\varepsilon)$ be the supremum of the infimal local-isometric
extraction error among strategies with deficit at most
$\varepsilon$. Theorem~\ref{thm:sharp-path-dimension} proves
\[
 \frac15\min\{1,d\sqrt\varepsilon\}
 \leq\omega_d(\varepsilon)
 \leq10^4\min\{1,d\sqrt\varepsilon\}.
\]
Its lower witnesses use the original ideal measurements and a pure
state with linearly perturbed Schmidt coefficients. Optimizing over
every local isometry and every junk state gives the lower bound.
Thus the rank dependence in Theorem~A has the optimal order for
this path family.

For a geometric target, define $\omega_q$ in the same manner.
Theorem~\ref{thm:sharp-geometric-parameter} and
Corollary~\ref{cor:path-sharp-geometric-modulus} give, uniformly for
$1/2\leq q<1$ and $\varepsilon\geq0$,
\[
 \frac16\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}
 \leq\omega_q(\varepsilon)
 \leq7680000\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}.
\]
The order of the factor $(1-q)^{-1}$ is therefore necessary.
The proof determines the exact target fidelity obtainable by any
product local channels from a geometric state with a smaller
parameter.

The state maps can also be chosen to certify both observed
question-zero measurements simultaneously. Define the weighted
prefix operator by
\[
 (K_cb)_0=0,\qquad
 (K_cb)_j=\sum_{i=1}^j(c_j/c_i)b_i,
 \qquad\kappa_c=\|K_c\|_{\ell^2\to\ell^2}.
\]
For finite rank, $\kappa_c\leq\sqrt{d(d-1)/2}$, while consecutive
ratios bounded above by $q<1$ give
$\kappa_c\leq(1-q)^{-1}$, including in infinite rank.

\begin{maintheorem}[Simultaneous certification of the original measurements]
\label{main:original-two-party-measurements}
Suppose $\rho>0$ is a lower bound for all adjacent Schmidt ratios
and $\kappa_c<\infty$, and put
\[
 C_c=3400\rho^{-6}
       +\kappa_c(12600\rho^{-8}+20400\rho^{-6}).
\]
There are local isometries with state error at most
$C_c\sqrt{F_c(p)}$ under which the original question-zero POVM
effects of Alice and Bob satisfy
\[
 \left(\sum_j\|W_AW_BM_{0,j}\psi
                -c_j|jj\rangle\otimes\zeta\|^2\right)^{1/2}
 \leq(C_c+1700\rho^{-6})\sqrt{F_c(p)},
\]
\[
 \left(\sum_j\|W_AW_BN_{0,j}\psi
       -((I\otimes\mathsf N_{0,j})\psi_c)\otimes\zeta\|^2
                                                    \right)^{1/2}
 \leq(C_c+21000\rho^{-8})\sqrt{F_c(p)}.
\]
Here $\mathsf N_{0,j}$ are the prescribed ideal Bob projectors.
The conclusion holds for finite or countable outcomes and an
untouched purification. At zero deficit, exact certification of
both original measurements holds for every countable Schmidt
spectrum, without the uniform $\rho$ or finite $\kappa_c$
hypotheses.
\end{maintheorem}

Theorem~\ref{thm:simultaneous-original-bob-measurement} proves the
quantitative statement, and
Corollary~\ref{cor:exact-countable-original-measurements} gives its
unrestricted exact endpoint. The proof splits Bob's observed coarse
blocks into an exact partition and replaces the adjacent local
unitaries by exact swaps on one common enlargement. This makes
the entire Bob extraction map intertwine the prescribed tilted
measurement. Opposite-party operators then control the leakage
between original POVM effect vectors and their projective dilations.

Theorem~\ref{thm:path-criterion} characterizes robustness of the path score by $\kappa_c<\infty$, even when the ratios have infimum zero. Theorem~\ref{thm:binary-tree} gives a robust alternative for every square-summable power law. If $c_j/c_{j-1}\to1$, Theorem~\ref{thm:countable-path-robustness-failure}
constructs finite-dimensional maximally entangled strategies with
$F_c\to0$ and a fixed positive extraction-error lower bound.
The exact self-test remains valid at zero deficit. This obstruction
concerns the single path score; the escaping strategies do not
approximate the complete target correlation table.

\subsection{Classical values and operational consequences}

The coefficient normalization gives a bounded-payoff game on the
eight used question pairs. Its acceptance probability is
$1/2-F_c/224$. For both finite and countable answer sets, the exact
quantum value is $1/2$ and the exact classical value is
\[
 \frac12-\frac{b_c}{224},
 \qquad b_c=\beta_{(0,1)}-\alpha_{(0,1)}-2>0,
\]
where the first-edge tilted-CHSH parameters are defined below.
Constant-zero answers attain the classical optimum. The same lower
bound $F_c\geq b_c$ holds for every separable shared state.
Theorem~\ref{thm:universal-exact-classical-bound} and
Corollaries~\ref{cor:countable-exact-classical-bound}--
\ref{cor:universal-separable-state-bound} give the proofs.

Because the local extraction leaves the purification untouched,
the score also controls an adversary's information about Alice's
original computational outcome. If $\eta$ is a proved extraction
bound, then
$p_{\mathrm{guess}}(J\mid E)\leq\min\{1,c_0^2+\eta\}$,
including countably many outcomes. For finite targets and
$\eta\leq1/2$, both one-way distillable entanglements of the original
state are at least
\[
 \left[H(c^2)-3\eta\log_2d-2h_2(\eta)\right]_+
\]
ebits per copy. These statements require no entropy bound on the
discarded systems. Section~\ref{sec:universal-operational-consequences}
defines the operational quantities and proves the estimates.

For the infinite target, one can first send every label beyond a
finite cutoff to one erasure outcome and then apply finite-dimensional
entropy continuity and one-way hashing. If the geometric target is
extracted with $0<\eta\leq1/2$, write
\[
 H(q)=-\log_2(1-q^2)-\frac{2q^2}{1-q^2}\log_2q,
 \qquad
 R=\left\lceil\frac{\log(1/\eta)}{-2\log q}\right\rceil.
\]
Both original one-way distillation rates are at least
\[
 \left[(1-\eta)H(q)-3\eta\log_2(R+1)-3h_2(\eta)\right]_+.
\]
For fixed $q$, this tends to $H(q)$ as the score deficit tends to
zero. Theorem~\ref{thm:infinite-target-distillation} proves a general
finite-output estimate for every countable target; no energy or
entropy condition is imposed on the unknown realization.

\subsection{Relation to earlier results}

Coladangelo, Goh and Scarani proved that every finite-dimensional pure
bipartite state admits self-testing correlations with three Alice
questions and four Bob questions
\cite{ColadangeloGohScarani2017}. Their construction uses overlapping
two-dimensional Schmidt blocks. Coladangelo and Stark subsequently
gave a robustness estimate of order $d^3\varepsilon^{1/4}$ for these
correlations \cite[Theorem~3 and Appendix~B]{ColadangeloStark2017}.
The present proof retains this constant-question structure and gives
an explicit square-root estimate with the dependence on unequal
Schmidt coefficients displayed.

The single-score problem was posed separately. Coladangelo proved a
Bell-inequality self-test for maximally entangled states in every rank
and proposed a family intended to cover every pure bipartite state
\cite[Section~3, Conjecture~1]{ColadangeloBell2018}. Our family proves
the universal existence conclusion with an optimal robustness
exponent. Its coefficients differ from the particular family in
equation~(22) of that paper, whose exact proposed formula is a separate
question. For maximally entangled states, square-root robustness in
every finite dimension was also obtained by Meyer, \v{S}upi\'c,
Grosshans and Markham through Heisenberg--Weyl tests
\cite{MeyerSupicGrosshansMarkham2025}. Our conclusion permits every
finite Schmidt spectrum in one fixed question scenario.

Coladangelo and Stark's countable-answer work explicitly asked
whether its infinite-dimensional target states could be self-tested
\cite[Conclusion, question~(ii)]{ColadangeloStark2017}.
Their later finite-answer construction separated finite and infinite
spatial correlations \cite{ColadangeloStark2018}. Nielsen proved
exact self-testing of geometric Schmidt spectra from that
construction \cite[Theorem~25]{Nielsen2019}. Theorem~B answers the existence question in (ii) for every infinite Schmidt spectrum. It establishes
exact self-testing for every countable Schmidt spectrum by a single
Bell functional. Its quantitative assertion gives uniform
square-root robustness for geometric spectra and the more general
displayed ratio class. The finite number of questions and the
countable answer alphabet are part of that statement.

\subsection{The proof mechanism}

A family of local projections need not be made exactly orthogonal
before it can be used for extraction. Its rectangular analysis map
has a polar isometric completion whose error is linear in the
original completeness and consistency residuals.
Theorem~\ref{thm:linear-polar-extraction} proves this estimate for
general projection families and arbitrary spectator systems.

A weighted two-dimensional block can then be controlled without
normalizing by its probability. We complete its missing outcomes
with an ideal tilted qubit pair inside a positive operator
certificate. The completed deficit is a linear functional of the
original probabilities. A bounded opposite-party operator controls
the block commutator, so the complete sum-of-squares certificate can
be restricted to the original block. Removing the auxiliary pair
gives local unitaries and spectral projections on the original
spaces. The sum of the nonnegative completed deficits and observed
block disagreements is $F_c$.

Weighted edge relations propagate along the ordered Schmidt path.
Their exact weights are $c_j/c_i$. For uniformly decreasing spectra,
the resulting convolution has a bounded norm independent of rank.
The spectral projections also have a bounded analysis operator,
which permits the polar construction on countably many labels.
Every fixed route remains finite, so zero deficit extracts an
arbitrary countable Schmidt spectrum without uniform ratio bounds.

\section{Extraction by rectangular polar decomposition}
\label{sec:rectangular-polar-extraction}

All Hilbert spaces in this section may be infinite dimensional.  An
additional Hilbert space $\mathcal H_E$ is allowed throughout, and every
local map acts as the identity on $\mathcal H_E$.  No bound depends on
any of these dimensions.

\begin{lemma}[Polar completion on one vector]
\label{lem:rectangular-polar-completion}
Let $V:\mathcal H\longrightarrow\mathcal K$ be bounded and put $S=V^*V$.
Embed $\mathcal K$ in $\mathcal K\oplus\mathcal H$ and denote the
corresponding enlarged operator by $\widetilde V=(V,0)$.
There is an isometry $W:\mathcal H\longrightarrow
\mathcal K\oplus\mathcal H$ such that $\widetilde V=W\sqrt S$ and,
for every vector $\xi$ with any spectator factor,
\[
 \|(W-\widetilde V)\xi\|\leq\|(S-I)\xi\|.
\]
The map $W$ depends on $V$, independently of $\xi$.
\end{lemma}

\begin{proof}
Let $J$ be the polar partial isometry of $V$, whose final space is
$\overline{\operatorname{ran}V}$, and let $K$ be the projection onto
$\ker V$.  Then $Wv=(Jv,Kv)$ is an isometry and
$\widetilde V=W\sqrt S$.  Functional calculus and
the scalar inequality $|1-\sqrt s|\leq|1-s|$ for $s\geq0$ yield
\[
 \|(W-\widetilde V)\xi\|^2
 =\langle\xi,(I-\sqrt S)^2\xi\rangle
 \leq\langle\xi,(I-S)^2\xi\rangle.
\]
Tensoring the positive operator inequality with an identity proves the
spectator assertion.
\end{proof}

\begin{theorem}[A linear extraction estimate]
\label{thm:linear-polar-extraction}
Let $\psi\in\mathcal H_A\otimes\mathcal H_B\otimes\mathcal H_E$ be a
unit vector.  Let $P_0,\ldots,P_{d-1}$ and $Q_0,\ldots,Q_{d-1}$ be
orthogonal projections on Alice's and Bob's spaces, respectively.  Within
either family the projections need not be mutually orthogonal or sum to
the identity.  Let $U_i,V_i$ be local unitaries, and let $c_i>0$ with
$\sum_i c_i^2=1$.  Define
\begin{align*}
 a&=\left\|\left(\sum_iP_i-I\right)\psi\right\|,&
 \delta_i&=\|(P_i-Q_i)\psi\|,\\
 o^2&=\sum_{i\ne j}\|P_iP_j\psi\|^2,&
 r_i&=\left\|\left(U_iV_iP_i-
                  \frac{c_i}{c_0}P_0\right)\psi\right\|.
\end{align*}
There are local isometries $W_A,W_B$ and a unit vector $\zeta$ such that,
with $\psi_c=\sum_i c_i|ii\rangle$,
\begin{equation}\label{eq:general-polar-extraction-bound}
 \|(W_A\otimes W_B\otimes I_E)\psi-\psi_c\otimes\zeta\|
 \leq2\left[
 a+\sqrt d\left(a+\sum_i\delta_i\right)
 +\sqrt{d\sum_i\delta_i^2}+o+\sqrt{\sum_i r_i^2}
 \right].
\end{equation}
The isometries depend only on the displayed local operators.  The vector
$\zeta$ is obtained by normalizing $P_0\psi/c_0$ when this vector is
nonzero.  If every residual $a,\delta_i,r_i,\|P_iP_j\psi\|$ is at most
$\eta$, the right side is at most $12d^{3/2}\eta$ for $d\geq2$.
\end{theorem}

\begin{proof}
Define rectangular local operators
\[
 T_A=\sum_i|i\rangle\otimes U_iP_i,
 \qquad T_B=\sum_i|i\rangle\otimes V_iQ_i.
\]
Their Gram operators are $S_A=\sum_iP_i$ and $S_B=\sum_iQ_i$.
When using the preceding lemma, embed the additional copy of the input
space into $|0\rangle\otimes\mathcal H$ in the second summand of
$\mathbb C^d\otimes(\mathcal H\oplus\mathcal H)$.
Thus the $d$ output labels remain the same, and every original raw map
is placed in the first summand of its enlarged junk space.  We suppress
these isometric inclusions in the formulas below.
Lemma~\ref{lem:rectangular-polar-completion} gives isometries $W_A,W_B$
with
\[
 \|(W_A-T_A)\psi\|\leq a,\qquad
 \|(W_B-T_B)\psi\|\leq b,
 \quad b:=\|(S_B-I)\psi\|\leq a+\sum_i\delta_i.
\]
Since $\|T_A\|^2=\|S_A\|\leq d$, and Bob's isometry preserves the
norm of an Alice-local error,
\begin{equation}\label{eq:polar-two-map-replacement}
 \|(W_AW_B-T_AT_B)\psi\|\leq a+\sqrt d\,b.
\end{equation}
Here and below juxtaposed maps on opposite parties mean their tensor
product, with the output registers placed first.

Orthogonality of the output labels $(i,j)$ gives
\begin{align*}
 &\left\|T_AT_B\psi-
       \sum_{i,j}|ij\rangle U_iV_jP_iP_j\psi\right\|^2\\
 &\hspace{25mm}=
       \sum_{i,j}\|P_i(Q_j-P_j)\psi\|^2
       \leq d\sum_j\delta_j^2.
\end{align*}
Removing the terms with $i\ne j$ costs exactly $o$, while $P_i^2=P_i$
identifies the remaining terms with $|ii\rangle U_iV_iP_i\psi$.
The route residuals then give
\[
 \left\|\sum_i|ii\rangle U_iV_iP_i\psi-
       \psi_c\otimes\frac{P_0\psi}{c_0}\right\|
       =\sqrt{\sum_i r_i^2}.
\]
These estimates bound the distance from the unit vector $W_AW_B\psi$
to the last product by the bracket in
\eqref{eq:general-polar-extraction-bound}.  Normalizing its second factor
costs at most the same amount.  If that factor is zero, the bracket is at
least one and any unit vector $\zeta$ gives the stated bound.  The final
uniform estimate follows from $o\leq\sqrt{d(d-1)}\eta$.
\end{proof}

\begin{corollary}[An exact Alice partition]
\label{cor:exact-alice-polar-extraction}
In Theorem~\ref{thm:linear-polar-extraction}, suppose that $(P_i)_i$ is a
projective measurement.  Then the sharper estimate is
\begin{equation}\label{eq:exact-alice-polar-bound}
 \|(W_A\otimes W_B\otimes I_E)\psi-\psi_c\otimes\zeta\|
 \leq2\left[\sum_i\delta_i+
                   \sqrt{\sum_i\delta_i^2}+
                   \sqrt{\sum_i r_i^2}\right].
\end{equation}
Moreover, for every $i$, the same bound holds for the distance from
$W_AW_BP_i\psi$ to $c_i|ii\rangle\otimes\zeta$.  For the Bob vector
$W_AW_BQ_i\psi$, add $\delta_i$ to the right side.
\end{corollary}

\begin{proof}
Now $T_A$ is already an isometry, so take $W_A=T_A$ and $a=o=0$.
Replace all Bob projections directly by the exact Alice partition.
For each $j$, completeness of $(P_i)_i$ gives
\[
 \sum_i\|P_i(Q_j-P_j)\psi\|^2
   =\|(Q_j-P_j)\psi\|^2.
\]
Thus the raw replacement costs $\sqrt{\sum_j\delta_j^2}$, while the
Bob polar correction costs $b\leq\sum_j\delta_j$.  This proves
\eqref{eq:exact-alice-polar-bound}.  The identity
$W_AP_i=(|i\rangle\langle i|\otimes I)W_A$ gives the Alice-projector
claim by applying a contraction to the state estimate.  The Bob claim
then follows from the consistency residual.
\end{proof}

\subsection*{Relation to earlier extraction criteria}
The hypotheses of Theorem~\ref{thm:linear-polar-extraction} are those of
the robust projection-and-unitary criterion in
Coladangelo--Stark~\cite[Lemma~3]{ColadangeloStark2017}, expressed with
individual residuals.  Their bound is proportional to the square root
of a common residual tolerance.  The rectangular polar construction
above is linear in that tolerance and preserves an arbitrary spectator.
Passing from a correlation error to these operator residuals is a
separate step; no correlation robustness exponent follows from this
lemma without that step.

\section{A quantitative tilted-CHSH estimate on a prescribed block}
\label{sec:weighted-block-deficit}

We use the sum-of-squares identities of Bamps--Pironio
\cite[Appendix~A]{BampsPironio2015}.  The argument below explains how to
apply them on an original outcome block without losing a square root
when its weight is small.  In particular, no division by a block
probability occurs.

Fix $0<\theta\leq\pi/4$, and write
\[
 s=\sin(2\theta),\quad c=\cos(2\theta),\quad
 h=\sqrt{1+s^2},\quad \alpha=2c/h,\quad \beta=4/h.
\]
For four reflections $A_0,A_1,B_0,B_1$, with cross-party commutation,
put
\begin{align*}
 T&=\alpha A_0+A_0(B_0+B_1)+A_1(B_0-B_1),\\
 S_1&=\beta I-T,\\
 S_2&=\alpha A_1-A_0(B_0-B_1)-A_1(B_0+B_1),\\
 S_3&=2A_0-\tfrac\beta2(B_0+B_1)
             +\tfrac\alpha2\{A_0(B_0+B_1)-A_1(B_0-B_1)\},\\
 S_4&=2A_1-\tfrac\beta2(B_0-B_1)
             +\tfrac\alpha2\{A_0(B_0-B_1)-A_1(B_0+B_1)\},\\
 S_5&=A_1\left(-\tfrac c2 S_2-\tfrac h2 S_4\right),\qquad
 Z=\tfrac h2(B_0+B_1),\quad X=\tfrac h{2s}(B_0-B_1).
\end{align*}
The following identities hold in the universal algebra generated by the
four reflections:
\begin{align}
 \beta I-T&=\frac{S_1^2+S_2^2}{2\beta}
           =\frac{S_3^2+S_4^2}{2\beta},
                         \label{eq:bp-two-sos}\\
 A_0-Z&=\frac h{4s^2}\{cS_1+hS_3+2cS_5\},
                         \label{eq:bp-z-identity}\\
 \sin\theta A_1(I+Z)-\cos\theta X(I-A_0)
   &=\frac h{8\sin\theta}\{(c-2)S_2+hS_4\},
                         \label{eq:bp-weighted-identity}\\
 X-s^{-1}A_1(I-cZ)&=\frac h{2s}A_1S_5.
                         \label{eq:bp-mirror-identity}
\end{align}
They follow by expansion using only $A_x^2=B_y^2=I$, cross-party
commutation, $c^2+s^2=1$ and $h^2=1+s^2$.
In particular, $T\leq\beta I$.  If
$\|S_i\xi\|\leq u$ for $i=1,2,3,4$, then
\begin{align}
 \|(A_0-Z)\xi\|&\leq k_Zu,&
 k_Z&=\frac{(1+c)(c+h)}{2s^2}\leq\frac3{s^2},
                         \label{eq:bp-z-bound}\\
 \|\{\sin\theta A_1(I+Z)-\cos\theta X(I-A_0)\}\xi\|
     &\leq k_Wu,&
 k_W&=\frac{h(2-c+h)}{8\sin\theta}\leq\frac2s.
                         \label{eq:bp-weighted-bound}
\end{align}

\begin{lemma}[A bounded opposite-party operator]
\label{lem:bounded-tilted-mirror}
For the same reflections let
\[
 g=1-ch=1-\sqrt{1-s^4}>0,
 \qquad M=s(I-cZ)^{-1}X.
\]
The operator $M$ acts on Bob's space, and
\begin{equation}\label{eq:bounded-tilted-mirror}
 \|M\|\leq\frac hg\leq\frac3{s^4},\qquad
 \|(M-A_1)\xi\|\leq\frac{h(c+h)}{4g}u
                                      \leq\frac{2u}{s^4}
\end{equation}
whenever the four residuals above are at most $u$.
\end{lemma}

\begin{proof}
One has $\|Z\|\leq h$ and $\|X\|\leq h/s$, so $I-cZ$ is invertible
with inverse norm at most $g^{-1}$.  Multiplying
\eqref{eq:bp-mirror-identity} on the left by $s(I-cZ)^{-1}$ gives
\[
 M-A_1=\tfrac h2(I-cZ)^{-1}A_1S_5.
\]
Now $\|S_5\xi\|\leq(c+h)u/2$.  Finally,
$g=s^4/(1+\sqrt{1-s^4})\geq s^4/2$, $h\leq\sqrt2$ and
$c+h\leq1+\sqrt2$ give the displayed numerical bounds.
\end{proof}

\subsection{Completion and restriction}

Now $A_0,A_1,B_0,B_1$ denote \emph{partial reflections}: they are
self-adjoint with spectrum in $\{-1,0,1\}$.  Put
\[
 F_x=I-A_x^2,\qquad G_y=I-B_y^2,
 \qquad P=A_0^2,\quad R=A_1^2.
\]
Let $\psi$ be an arbitrary unit vector, with an untouched spectator, and
define the observed flag discrepancy
\begin{equation}\label{eq:block-flag-budget}
 f^2=\sum_{x,y=0}^1\|(F_x-G_y)\psi\|^2.
\end{equation}

Use, solely in the proof, the auxiliary vector
$\varphi_\theta=\cos\theta|00\rangle+\sin\theta|11\rangle$ and its
ideal reflections
\[
 a_0=Z_2,\quad a_1=X_2,\quad
 b_0=(Z_2+sX_2)/h,\quad b_1=(Z_2-sX_2)/h.
\]
Define reflections on the enlarged local spaces by
\begin{equation}\label{eq:ancillary-tilted-completion}
 \widehat A_x=A_x\otimes I+F_x\otimes a_x,
 \qquad
 \widehat B_y=B_y\otimes I+G_y\otimes b_y.
\end{equation}
Their tilted-CHSH deficit on $\phi=\psi\otimes\varphi_\theta$ is
\begin{equation}\label{eq:completed-block-budget}
 \Delta=\beta-\langle\phi,
       T(\widehat A_0,\widehat A_1,\widehat B_0,\widehat B_1)\phi\rangle
       \geq0,
 \qquad u=\sqrt{2\beta\Delta},\quad L=u+f.
\end{equation}
Every entry in this expectation is a linear combination of the original
Alice--Bob outcome probabilities.  The auxiliary state in
\eqref{eq:ancillary-tilted-completion} is never supplied to the devices
or used in either final extraction map.

\begin{theorem}[Restriction to the original block]
\label{thm:weighted-block-restriction}
Define the reflections on the original spaces
\[
 A_x^\circ=A_x+F_x,\qquad B_y^\circ=B_y+G_y.
\]
For the original subnormalized vector $\xi=P\psi$,
\begin{equation}\label{eq:restricted-sos-budget}
 \|S_i(A^\circ,B^\circ)\xi\|\leq D
       :=\frac{60L}{s^4}\qquad(i=1,2,3,4).
\end{equation}
Consequently,
\begin{equation}\label{eq:original-block-deficit}
 0\leq\langle\xi,\{\beta I-T(A^\circ,B^\circ)\}\xi\rangle
       \leq\frac{D^2}{\beta}.
\end{equation}
These estimates have no dependence on $\|P\psi\|^{-1}$.
\end{theorem}

\begin{proof}
Equation~\eqref{eq:bp-two-sos} bounds every completed residual
$\|\widehat S_i\phi\|$ by $u$.  Apply
Lemma~\ref{lem:bounded-tilted-mirror} to these completed reflections.
It gives a Bob operator $M$ with
$\|M\|\leq3/s^4$ and
$\|(M-\widehat A_1)\phi\|\leq2u/s^4$.
Since $\widehat A_1$ commutes with $R$, and $M$ commutes with both $P$
and $R$, telescoping through $R\phi$ gives
\[
 \|[P,\widehat A_1]\phi\|
 \leq2\|(M-\widehat A_1)\phi\|
       +(1+\|M\|)\|(P-R)\psi\|
 \leq\frac{6L}{s^4}=:\chi.
\]
Here $\|(P-R)\psi\|\leq\sqrt2 f$, by comparing both flags with $G_0$
and applying Cauchy--Schwarz to the two discrepancy norms.

Every $S_i$ contains at most one Alice generator and one Bob generator
in each monomial.  The projection $P$ commutes with $\widehat A_0$ and
with all Bob operators.  The sum of the absolute coefficients of
monomials involving $\widehat A_1$ is at most four in each $S_i$.
Moreover,
$[P,\widehat A_1]\widehat B_y\phi
 =\widehat B_y[P,\widehat A_1]\phi$.
It follows that
\begin{equation}\label{eq:restricted-completed-sos}
 \|\widehat S_iP\phi\|\leq u+4\chi\qquad(i=1,2,3,4).
\end{equation}

To remove the auxiliary pair, first note that
\[
 \|F_1P\psi\|=\|F_1(P-R)\psi\|\leq2f,
 \qquad \|G_yP\psi\|\leq f.
\]
The second bound uses the commuting projections $G_y,P$ and the
corresponding flag discrepancy.  Consequently, on $P\phi$ the
differences between completed and original reflections have norms at
most $0,4f,2f,2f$ for $A_0,A_1,B_0,B_1$, respectively.
For a cross-party product the first difference can be commuted past
Bob's unitary; thus its norm is at most $2f$ for $A_0B_y$ and $6f$ for
$A_1B_y$.  In the four polynomials $S_i$, replacement therefore costs
at most $32f$: the respective bounds for $S_1,S_2,S_3,S_4$ are
$16f,24f,24f,32f$, because $\alpha\leq2$ and $\beta\leq4$.
Combining this with~\eqref{eq:restricted-completed-sos} gives
\[
 \|S_i(A^\circ,B^\circ)P\psi\|
 \leq u+4\chi+32f\leq60L/s^4.
\]
The auxiliary vector has norm one and has disappeared from every
operator in this last line.  Applying the original sum-of-squares
identity proves~\eqref{eq:original-block-deficit}.
\end{proof}

\subsection{Original outcome projections and weighted local unitaries}

Write $P_+=(P+A_0)/2$, $P_-=(P-A_0)/2$, and define operators on the
original Bob space by
\[
 Z_0=\tfrac h2(B_0+B_1),\qquad
 X_0=\tfrac h{2s}(B_0-B_1),
 \quad Q_+=\boldsymbol1_{[1/2,\infty)}(Z_0),\quad
 Q_-=\boldsymbol1_{(-\infty,-1/2]}(Z_0).
\]
Let $V=\operatorname{sign}(X_0)$, assigning the sign $+1$ on the kernel,
and put $U=A_1+F_1$.

\begin{corollary}[Weighted edge estimates]
\label{cor:weighted-original-edge}
The two original local unitaries $U,V$ and the Bob projections $Q_\pm$
satisfy
\begin{align}
 \|(P_\pm-Q_\pm)\psi\|&\leq\frac{400L}{s^6},
                            \label{eq:weighted-edge-consistency}\\
 \|(UVP_- -\tan\theta\,P_+)\psi\|
                         &\leq\frac{700L}{s^8}.
                            \label{eq:weighted-edge-route}
\end{align}
All maps and projections here act on the original local spaces.
\end{corollary}

\begin{proof}
Apply~\eqref{eq:bp-z-bound} and~\eqref{eq:bp-weighted-bound} to the
original reflections on $\xi=P\psi$, with residual bound $D$.
Write
$Z^\circ=h(B_0^\circ+B_1^\circ)/2$ and
$X^\circ=h(B_0^\circ-B_1^\circ)/(2s)$.
The missing flags give
\[
 \|(A_0-Z_0)P\psi\|\leq k_ZD+hf,
 \qquad \|Z_0(I-P)\psi\|\leq hf.
\]
Thus $\|(A_0-Z_0)\psi\|\leq k_ZD+2hf$.
Since $A_0$ and $Z_0$ commute, their joint spectral calculus and the
scalar inequalities
\[
 |\boldsymbol1_{\{a=1\}}-\boldsymbol1_{\{z\geq1/2\}}|
 \leq2|a-z|,\qquad
 |\boldsymbol1_{\{a=-1\}}-\boldsymbol1_{\{z\leq-1/2\}}|
 \leq2|a-z|
 \quad(a\in\{-1,0,1\})
\]
give the consistency errors at most $2k_ZD+4hf\leq400L/s^6$.

For rounding $X_0$, the exact identity
\begin{equation}\label{eq:partial-xy-square-identity}
 X_0^2-I=s^{-2}(I-Z_0^2)
                    -\frac{h^2}{2s^2}(G_0+G_1)
\end{equation}
implies
\[
 \|(X_0^2-I)P_-\psi\|
 \leq\frac{(1+h)(k_ZD+hf)+h^2f}{s^2}
 \leq\frac{8D}{s^4}+\frac{6f}{s^2}.
\]
We used $\|Z_0\|\leq h$, $A_0^2P_-=P_-$, and the fact that all Bob
operators commute with $P_-$.
The scalar inequality $|\operatorname{sign}(x)-x|\leq|x^2-1|$ then
bounds $\|(V-X_0)P_-\psi\|$ by the same expression.

The weighted identity on $P\psi$, followed by replacing $Z^\circ$
with $A_0^\circ$, gives
\[
 \|\{X^\circ P_- -\tan\theta\,UP_+\}\psi\|
 \leq\frac{k_W+\sin\theta\,k_Z}{2\cos\theta}D
 \leq\frac{3D}{s^2}.
\]
Also $\|(X^\circ-X_0)P_-\psi\|\leq hf/s$.
The preceding three estimates show
\[
 \|\{VP_--\tan\theta\,UP_+\}\psi\|
 \leq11D/s^4+8f/s^2\leq700L/s^8.
\]
Multiplication on the left by the Alice reflection $U$ proves
\eqref{eq:weighted-edge-route}.
\end{proof}

\section{A single Bell inequality for every pure bipartite state}
\label{sec:universal-bell-test}

Let
\[
 \psi_c=\sum_{j=0}^{d-1}c_j|jj\rangle,
 \qquad c_0\geq c_1\geq\cdots\geq c_{d-1}>0,
 \qquad\sum_jc_j^2=1,
\]
where $d\geq2$ is the Schmidt rank.  Put
\[
 \rho=\min_{1\leq j<d}\frac{c_j}{c_{j-1}}>0.
\]
There are three Alice questions $x=0,1,2$, four Bob questions
$y=0,1,2,3$, and $d$ answers on each side.  Only the eight question
pairs
\[
 \mathcal Q=\{0,1\}\times\{0,1\}
       \ \cup\ \{0,2\}\times\{2,3\}
\]
are used.  The ideal measurements have the overlapping two-dimensional
blocks of Coladangelo--Goh--Scarani~\cite{ColadangeloGohScarani2017}.
For definiteness, we use path matchings and leave unmatched endpoints
as computational-basis singleton outcomes.

\subsection{The explicit functional}

For the path edge $e=(j-1,j)$, put
\[
 \begin{gathered}
 \theta_e=\arctan(c_j/c_{j-1}),\qquad
 s_e=\sin(2\theta_e),\qquad c_e=\cos(2\theta_e),\\
 h_e=\sqrt{1+s_e^2},\qquad \alpha_e=2c_e/h_e,\qquad\beta_e=4/h_e.
 \end{gathered}
\]
The subscript on $c_e$ denotes the cosine for an edge; the symbols $c_j$
continue to denote the Schmidt coefficients.  Even matchings
$(0,1),(2,3),\ldots$ use Alice questions $0,1$ and Bob questions $0,1$.
Odd matchings $(1,2),(3,4),\ldots$ use Alice questions $0,2$ and Bob
questions $2,3$.  Within each such pair of question sets, write the
local question indices as $u,v\in\{0,1\}$.

Define the real functions on answers
\[
 t_e(a)=\begin{cases}1&a=j-1,\\-1&a=j,\\0&\text{otherwise},\end{cases}
 \qquad f_e(a)=1-t_e(a)^2.
\]
On an auxiliary qubit pair, used here only to specify scalar
coefficients, set
\[
 \varphi_e=\cos\theta_e|00\rangle+\sin\theta_e|11\rangle,
 \quad a_0=Z_2,\ a_1=X_2,\quad
 b_0=(Z_2+s_eX_2)/h_e,\ b_1=(Z_2-s_eX_2)/h_e.
\]
For every answer define the two-by-two reflections
\[
 K_{e,u}(a)=t_e(a)I+f_e(a)a_u,
 \qquad H_{e,v}(b)=t_e(b)I+f_e(b)b_v.
\]
Let $\sigma_{00}=\sigma_{01}=\sigma_{10}=1$ and
$\sigma_{11}=-1$.  The coefficients of an edge deficit are
\begin{align}
 q_{e,uv}(a,b)
 &=\sigma_{uv}\langle\varphi_e,
       \{a_u\otimes b_v-K_{e,u}(a)\otimes H_{e,v}(b)\}
                                  \varphi_e\rangle,
                                  \label{eq:universal-cross-coefficient}\\
 q_{e,A}(a)&=\alpha_e\{c_e t_e(a)^2-t_e(a)\},
                                  \label{eq:universal-marginal-coefficient}\\
 m_e(a,b)&=(f_e(a)-f_e(b))^2.
                                  \label{eq:universal-mismatch-coefficient}
\end{align}
The expressions are ordinary real numbers determined by the target.
For a nonsignalling correlation $p$, define
\begin{align}
 \Delta_e(p)&=\sum_{u,v,a,b}q_{e,uv}(a,b)
                  p(a,b\mid x_e(u),y_e(v))
          +\sum_aq_{e,A}(a)p_A(a\mid0),
                                  \label{eq:observable-completed-deficit}\\
 M_e(p)&=\sum_{u,v,a,b}m_e(a,b)
                  p(a,b\mid x_e(u),y_e(v)),\\
 F_c(p)&=\sum_{e\text{ a path edge}}\{\Delta_e(p)+M_e(p)\}.
                                  \label{eq:universal-bell-deficit}
\end{align}
Here $x_e,y_e$ are the global question assignments just specified.
To express $F_c$ as one coefficient array on the eight question pairs,
represent every marginal term by
$p_A(a\mid0)=\sum_bp(a,b\mid0,0)$.

\begin{lemma}[Positivity and bounded coefficients]
\label{lem:universal-bell-positivity}
For every quantum correlation, including spatial strategies on arbitrary
Hilbert spaces with arbitrary POVMs,
\[
 \Delta_e(p)\geq0,\qquad M_e(p)\geq0,
 \qquad F_c(p)\geq0.
\]
The ideal state $\psi_c$ with the measurements below has $F_c=0$.
The coefficient array for $F_c$ has absolute values at most $14$.
More precisely, the bound is $14$ at question pair $(0,0)$ and $6$ at
each of the other seven pairs.  These bounds are independent of $d$ and
of the Schmidt coefficients.
\end{lemma}

\begin{proof}
First use projective measurements.  For one edge let $A_u$ and $B_v$
be the signed differences of its two outcome projections; their missing
flags are $F_u$ and $G_v$.  Expansion of
\eqref{eq:ancillary-tilted-completion} shows that
$\Delta_e(p)$ is exactly the completed tilted-CHSH deficit
\eqref{eq:completed-block-budget}, while
$M_e(p)=\sum_{u,v}\|(F_u-G_v)\psi\|^2$.
The sum-of-squares identity proves positivity.  Arbitrary POVMs have a
common local projective dilation, which preserves every probability,
so the same inequalities hold for them.

Alice's ideal question zero is the computational basis.  On every
even edge, question one is the $X_2$ eigenbasis, with its positive
eigenvector assigned the lower endpoint; question two does the same
on the odd edges.  Unmatched endpoints are computational singleton
outcomes.  Bob's first two questions have block observables $b_0,b_1$
on the even matching, and his last two have these observables on the
odd matching, with the same singleton convention.  In an active edge,
the normalized component of $\psi_c$ is $\varphi_e$ and the completed
operator attains $\beta_e$.  On the common inactive flag, the auxiliary
pair does so.  The flags agree exactly.  Thus every summand vanishes.

For fixed $u,v,a,b$, the cross coefficient of an edge has absolute value
at most two and vanishes if both answers are outside the edge.  At most
two edges in a matching meet one of the two answers.  Their total
absolute contribution is therefore at most four.  The mismatch sum is
at most two.  A marginal coefficient has absolute value at most four,
and at most two path edges contain a fixed answer.  Placing all marginal
terms at $(0,0)$ gives the asserted $14$ and $6$ bounds.
\end{proof}

\begin{theorem}[Universal square-root self-testing]
\label{thm:universal-square-root-self-test}
Let a spatial bipartite strategy, on arbitrary Hilbert spaces, use
arbitrary $d$-outcome POVMs and a state with purification
$\psi\in\mathcal H_A\otimes\mathcal H_B\otimes\mathcal H_E$.
If its correlation has Bell deficit $F_c(p)\leq\varepsilon$, there are
local isometries $W_A,W_B$ and a unit vector $\zeta$ such that
\begin{equation}\label{eq:universal-square-root-state}
 \|(W_A\otimes W_B\otimes I_E)\psi-\psi_c\otimes\zeta\|
        \leq 10^4 d\rho^{-8}\sqrt\varepsilon.
\end{equation}
If $M_{0,j}$ is Alice's original question-zero POVM effect, then the
same maps satisfy
\begin{equation}\label{eq:universal-original-effect-bound}
 \|(W_A\otimes W_B\otimes I_E)M_{0,j}\psi
              -c_j|jj\rangle\otimes\zeta\|
        \leq10^4 d\rho^{-8}\sqrt\varepsilon
        \quad(0\leq j<d).
\end{equation}
The maps depend on the local measurement operators and the target,
and act as the identity on the purifying system.
In particular, $F_c=0$ self-tests every pure bipartite state of Schmidt
rank $d$, using this single Bell inequality in the $3\times4$ question
scenario.
\end{theorem}

\begin{proof}
Begin with projective measurements and write $P_j$ for Alice's
question-zero projections.  For each edge apply
Corollary~\ref{cor:weighted-original-edge}, and put
\[
 L_e=\sqrt{2\beta_e\Delta_e(p)}+\sqrt{M_e(p)}.
\]
Since $\beta_e\leq4$, Cauchy--Schwarz gives
\begin{equation}\label{eq:summed-edge-budget}
 \left(\sum_e L_e^2\right)^{1/2}
 \leq\sqrt{8\sum_e\Delta_e(p)}+\sqrt{\sum_eM_e(p)}
 \leq3\sqrt{F_c(p)}.
\end{equation}
Also $s_e=2(c_j/c_{j-1})/(1+(c_j/c_{j-1})^2)\geq\rho$.

Choose Bob's projection $Q_0$ to be the positive spectral cutoff for
edge $(0,1)$, and choose $Q_j$ for $j\geq1$ to be the negative cutoff
for edge $(j-1,j)$.  Each edge contributes to at most two of these
choices.  Thus the consistency residuals satisfy
\begin{equation}\label{eq:all-outcome-consistency-budget}
 \left(\sum_j\|(P_j-Q_j)\psi\|^2\right)^{1/2}
          \leq1200\sqrt2\,\rho^{-6}\sqrt{F_c(p)}.
\end{equation}

Let $U_e,V_e$ be the edge unitaries.  Their route errors $b_e$ obey
\[
 \|(U_eV_eP_j-(c_j/c_{j-1})P_{j-1})\psi\|\leq b_e,
 \qquad
 \left(\sum_e b_e^2\right)^{1/2}
               \leq2100\rho^{-8}\sqrt{F_c(p)}.
\]
For vertex $j$ take the ordered product of the first $j$ Alice edge
unitaries, and the same ordered product of Bob's edge unitaries.
Call these products $U^{(j)},V^{(j)}$, and take both to be the identity
at $j=0$.  Cross-party commutation and telescoping give
\[
 \left\|\left(U^{(j)}V^{(j)}P_j-
                         \frac{c_j}{c_0}P_0\right)\psi\right\|
                 \leq\sum_{e\leq j} b_e.
\]
All intermediate coefficient ratios are at most one because the
Schmidt coefficients were sorted.  The matrix of prefix sums has
Frobenius norm $\sqrt{d(d-1)/2}$, and hence
\begin{equation}\label{eq:all-route-budget}
 \left(\sum_j r_j^2\right)^{1/2}
       \leq2100\sqrt{d(d-1)/2}\,\rho^{-8}\sqrt{F_c(p)}.
\end{equation}
The exact-Alice polar extraction bound now gives a state error at most
\begin{equation}\label{eq:universal-unrounded-constant}
 2\left\{1200\sqrt2(\sqrt d+1)\rho^{-6}
            +2100\sqrt{d(d-1)/2}\rho^{-8}\right\}\sqrt{F_c(p)}.
\end{equation}
For $d\geq2$ this is less than $8000d\rho^{-8}\sqrt{F_c(p)}$.
The same bound holds after any original Alice question-zero projection.

For POVMs choose common local Naimark isometries $J_A,J_B$ and
projective measurements $\Pi_{x,j}$ on the enlarged spaces.
Apply the preceding argument to $(J_A\otimes J_B)\psi$ and compose
its final isometries with $J_A,J_B$.  This proves the state assertion.
For the original effect $M_{0,j}=J_A^*\Pi_{0,j}J_A$, let $Q_j$ be
the constructed Bob projection.  Since $Q_j$ commutes with the range
projection $J_AJ_A^*$,
\[
 (I-J_AJ_A^*)\Pi_{0,j}J_A\psi
   =(I-J_AJ_A^*)(\Pi_{0,j}-Q_j)J_A\psi.
\]
Its norm is bounded by the consistency residual for $j$, at most
$1200\rho^{-6}\sqrt{F_c(p)}$.  Hence replacing the dilated projection
vector by $J_AM_{0,j}\psi$ costs at most this amount.  The margin between
$8000d$ and $10^4d$ covers it, proving
\eqref{eq:universal-original-effect-bound}.  All dilation, polar and
spectral constructions act locally, leaving $\mathcal H_E$ unchanged.
\end{proof}

\begin{corollary}[Correlation error and a bounded-payoff game]
\label{cor:universal-correlation-and-game}
Let $p_c$ be the ideal correlation.  If
\[
 \max_{(x,y)\in\mathcal Q}\sum_{a,b}
          |p(a,b\mid x,y)-p_c(a,b\mid x,y)|\leq\varepsilon,
\]
then both conclusions of Theorem~\ref{thm:universal-square-root-self-test}
hold with bound $8\cdot10^4d\rho^{-8}\sqrt\varepsilon$.
The Bell functional can also be converted to a game with acceptance
probabilities in $[0,1]$, uniformly distributed over $\mathcal Q$, whose
quantum value is $1/2$ and whose gap from that value is $F_c(p)/224$.
\end{corollary}

\begin{proof}
The coefficient bounds give
$F_c(p)\leq(14+7\cdot6)\varepsilon=56\varepsilon$.
For the game, let $f_{xy}(a,b)$ be the final coefficient array for
$F_c$.  Accept the answer pair with probability
$(14-f_{xy}(a,b))/28$.  Its mean acceptance is
$1/2-F_c(p)/224$, which proves the assertion.
\end{proof}

\begin{proposition}[Optimality of the square-root exponent]
\label{prop:universal-square-root-sharpness}
For every entangled target $\psi_c$, the exponent $1/2$ in
\eqref{eq:universal-square-root-state} is optimal over mixed spatial
strategies with an untouched purification.  This holds both for the
Bell deficit and for the correlation distance in the preceding
corollary.
\end{proposition}

\begin{proof}
For $0<t<1$, take a locally flagged mixture of the ideal strategy with
weight $1-t$ and a product-state strategy with weight $t$.  On the
second flag both parties always answer zero.  Purify the mixture with
orthogonal flags in $\mathcal H_E$.  The second strategy has
\[
 F_c=\beta_{(0,1)}-\alpha_{(0,1)}-2=:b_c>0,
\]
because only edge $(0,1)$ is active, and its tilted classical value is
$\alpha+2<\beta$.  The mixture therefore has Bell deficit $tb_c$,
and its correlation distance from the ideal is at most $2t$.

Under any local isometries, the reduced extracted state on the second
flag is a product state.  Its overlap with the rank-one projection onto
$\psi_c$ is at most $c_0^2$.  Orthogonality of the untouched purifying
flags shows that the total expectation of this projection is at most
$1-t(1-c_0^2)$.  Consequently its purification-vector distance from
$\psi_c\otimes\zeta$, for every unit junk vector $\zeta$, is at least
$\sqrt{t(1-c_0^2)}$.  This excludes any smaller asymptotic error order
than the square root of either deficit.
\end{proof}

\section{A rank-independent estimate and countably infinite targets}
\label{sec:countable-polar-self-testing}

All statements below concern spatial tensor-product strategies, with an
arbitrary untouched purification. A sum of a countable family of
positive operators denotes its strong limit when that limit is bounded.

\begin{lemma}[A bounded family of Bob projections]
\label{lem:bounded-bob-projection-family}
For the cutoffs $Q_i$ in the adjacent-edge construction,
\[
 \sum_iQ_i\leq16I.
\]
This holds for a finite or countably infinite outcome set and for
arbitrary projective measurement operators.
\end{lemma}

\begin{proof}
For one edge write
$Z_e=h_e(B_{e,0}+B_{e,1})/2$ and let $Q_{e,+},Q_{e,-}$ be its
positive and negative cutoffs at $\pm1/2$. Functional calculus gives
\[
 Q_{e,+}+Q_{e,-}\leq4Z_e^2.
\]
For self-adjoint operators, $(B_{e,0}+B_{e,1})^2\leq
2(B_{e,0}^2+B_{e,1}^2)$. Since $h_e^2\leq2$,
\[
 Z_e^2\leq B_{e,0}^2+B_{e,1}^2.
\]
Within one matching, $B_{e,v}^2$ is the sum of the two original
outcome projections belonging to $e$. The edges are disjoint, so
$\sum_eB_{e,v}^2\leq I$. Consequently
\[
 \sum_{e\text{ in one matching}}(Q_{e,+}+Q_{e,-})\leq8I.
\]
There are two matchings. Each selected $Q_i$ is one of these cutoffs,
and each cutoff is selected at most once. The assertion follows.
The same bounds hold for every finite partial sum and therefore prove
existence of the asserted bounded strong sum in the countable case.
\end{proof}

\begin{lemma}[Polar extraction from a bounded projection family]
\label{lem:countable-bounded-polar}
Let $I$ be finite or countable. Let $(P_i)_{i\in I}$ be an Alice
projective measurement, and let $(Q_i)_{i\in I}$ be Bob projections
such that $S_B=\sum_iQ_i\leq CI$. Let $U_i,V_i$ be local unitaries.
Let $c_i>0$, $\sum_i c_i^2=1$, and fix an index $0\in I$.
For a unit vector $\psi$ put
\[
 \delta^2=\sum_i\|(P_i-Q_i)\psi\|^2,
 \qquad
 r^2=\sum_i\left\|\left(U_iV_iP_i-
                  \frac{c_i}{c_0}P_0\right)\psi\right\|^2.
\]
If $\delta,r<\infty$, there are local isometries $W_A,W_B$ and a
unit vector $\zeta$ such that
\begin{equation}
 \left\|W_AW_B\psi-
       \left(\sum_i c_i\lvert ii\rangle\right)\otimes\zeta\right\|
 \leq2\{(\sqrt C+2)\delta+r\}.
 \label{eq:countable-bounded-polar}
\end{equation}
The same bound holds after an original Alice projection $P_i$.
\end{lemma}

\begin{proof}
On the full input space define the bounded analysis operators
\[
 A\xi=(P_i\xi)_i,\qquad B\xi=(Q_i\xi)_i.
\]
Then $A^*A=I$, $B^*B=S_B$, and $\|B\|\leq\sqrt C$.
Cross-party commutation and mutual orthogonality of the $P_i$ imply
\[
 \|(B^*A-I)\psi\|^2
 =\sum_i\|P_i(Q_i-I)\psi\|^2
 \leq\sum_i\|(P_i-Q_i)\psi\|^2=\delta^2.
\]
Here $B^*A=\sum_iP_iQ_i$ is the strong sum of mutually orthogonal
projections, so the displayed identity is valid also for countable
$I$. Since
\[
 S_B-I=B^*(B-A)+(B^*A-I),
\]
we obtain
\[
 \|(S_B-I)\psi\|\leq(\sqrt C+1)\delta.
\]

Now use the local rectangular maps
\[
 T_A=\sum_i\lvert i\rangle\otimes U_iP_i,
 \qquad T_B=\sum_i\lvert i\rangle\otimes V_iQ_i.
\]
The first is an isometry, and the second is bounded with Gram
operator $S_B$. The polar completion lemma on arbitrary Hilbert
spaces supplies a Bob isometry whose error on $\psi$ is at most
$(\sqrt C+1)\delta$. Replacing every Bob $Q_j$ by Alice's $P_j$
in the raw tensor product costs exactly $\delta$, because
\[
 \sum_{i,j}\|P_i(Q_j-P_j)\psi\|^2
 =\sum_j\|(Q_j-P_j)\psi\|^2.
\]
All off-diagonal labels then vanish. Replacing the remaining diagonal
vectors by $(c_i/c_0)P_0\psi$ costs $r$. The resulting vector is
$\sum_i c_i\lvert ii\rangle\otimes P_0\psi/c_0$. Normalize its
second factor, as in the finite polar argument, at a further cost
bounded by the sum of the preceding errors. This proves
\eqref{eq:countable-bounded-polar}. If $P_0\psi=0$, that sum is at
least one, so any unit junk vector gives the same conclusion.
The relation $T_AP_i=(\lvert i\rangle\langle i\rvert\otimes I)T_A$
proves the projection assertion. Every infinite series used above is
a Hilbert direct-sum expansion of finite squared norm; Tonelli's
theorem applies to the displayed nonnegative double sum.
\end{proof}

\begin{lemma}[The precise path error]
\label{lem:weighted-path-error}
Suppose adjacent-edge unitaries obey
\[
 \|(U_jV_jP_j-(c_j/c_{j-1})P_{j-1})\psi\|\leq b_j.
\]
Set $U^{(j)}=U_1\cdots U_j$ and $V^{(j)}=V_1\cdots V_j$.
Their route error satisfies
\[
 r_j:=\left\|\left(U^{(j)}V^{(j)}P_j-
                         \frac{c_j}{c_0}P_0\right)\psi\right\|
 \leq\sum_{i=1}^j\frac{c_j}{c_i}b_i.
\]
If $c_j/c_{j-1}\leq q<1$ for all $j$, then
\[
 \left(\sum_jr_j^2\right)^{1/2}
 \leq\frac1{1-q}\left(\sum_jb_j^2\right)^{1/2}.
\]
\end{lemma}

\begin{proof}
Opposite-party operators commute, so the products have the stated
edge order. Unitarity gives
$r_j\leq b_j+(c_j/c_{j-1})r_{j-1}$ with $r_0=0$.
Induction gives the first assertion. Under the ratio hypothesis,
$c_j/c_i\leq q^{j-i}$. Young's convolution inequality on $\ell^2$,
or a triangle inequality applied to the sum of shifted sequences,
gives the second assertion from $\sum_{m\geq0}q^m=(1-q)^{-1}$.
This argument applies without change to finite sequences extended
by zero and to countable sequences.
\end{proof}

\begin{theorem}[Exact self-testing of every countable Schmidt decomposition]
\label{thm:every-countable-pure-self-test}
Let
\[
 \psi_c=\sum_{j=0}^\infty c_j\lvert jj\rangle,
 \qquad c_0\geq c_1\geq\cdots>0,
 \qquad\sum_jc_j^2=1.
\]
The adjacent-edge functional $F_c$, with three Alice questions, four
Bob questions and countably many answers, is a single bounded
coefficient Bell functional with quantum minimum zero. Every spatial
strategy attaining $F_c=0$, including arbitrary POVMs and an
untouched purification, admits local isometries satisfying
\[
 W_AW_B\psi=\psi_c\otimes\zeta.
\]
The same maps satisfy, for every original Alice question-zero effect,
\[
 W_AW_BM_{0,j}\psi=c_j\lvert jj\rangle\otimes\zeta.
\]
No positive lower bound or strict upper bound on the consecutive
Schmidt coefficient ratios is required.
\end{theorem}

\begin{proof}
At every fixed question and answer pair, at most two edges contribute
to the cross and mismatch coefficients, and at most two edges
contribute a marginal coefficient. The sum of their absolute values
is bounded by $14$ or $6$ as in the finite construction. Summing
against a probability distribution proves absolute convergence and
allows interchange of the edge and answer sums. Thus $F_c$ equals
the sum of the completed nonnegative deficits and mismatch terms.
The direct sum of the ideal two-dimensional measurements attains
zero on the normalized target.

Suppose first that the measurements are projective and $F_c=0$.
Every nonnegative edge summand is zero. For each fixed edge its
parameter $s_j$ is strictly positive, even when these parameters have
no common positive lower bound. The weighted edge theorem therefore
gives exact consistency and exact transport on that edge. Choose
the same $Q_j$ as in the finite construction. Then
\[
 (P_j-Q_j)\psi=0,
 \qquad
 \left(U^{(j)}V^{(j)}P_j-\frac{c_j}{c_0}P_0\right)\psi=0
\]
for every $j$, since the route to any fixed $j$ contains finitely
many edges. Lemma~\ref{lem:bounded-bob-projection-family} gives
$\sum_jQ_j\leq16I$. Hence the countable polar extraction lemma
applies with $\delta=r=0$ and yields the exact product with the
target. The factor $P_0\psi$ cannot be zero, because that would make
every $P_j\psi$ zero, contrary to $\sum_jP_j=I$.

For countable-outcome POVMs use a common local Naimark dilation for
the finite family of questions. The projective argument applies on
the enlarged spaces, and the final local isometries compose with
the embeddings. Exact consistency with the Bob projection also
gives zero dilation leakage for each Alice effect, by the same
range-projection identity as in the finite theorem. This proves
both assertions on the original spaces.
\end{proof}

\begin{theorem}[Uniform stability for finite and infinite Schmidt rank]
\label{thm:uniform-finite-infinite-self-test}
Let the target be
\[
 \psi_c=\sum_{j\in I}c_j\lvert jj\rangle,
 \qquad \sum_jc_j^2=1,
\]
where $I=\{0,\ldots,d-1\}$ for any $d\geq2$, or $I=\mathbb N$.
Suppose
\[
 0<\rho\leq\frac{c_j}{c_{j-1}}\leq q<1
 \qquad (j\geq1).
\]
Use the same adjacent-edge coefficients and two path matchings as in
the universal Bell functional. In the countable case allow countably
many answers, while retaining exactly three Alice questions and four
Bob questions, of which eight pairs are used.

The functional $F_c$ is well-defined, is nonnegative on all spatial
quantum correlations, and has an ideal strategy with $F_c=0$. Its
coefficient bounds remain $14$ at $(0,0)$ and $6$ at the other used
pairs. For every strategy with arbitrary POVMs and untouched
purification, there are local isometries and a unit vector $\zeta$
such that the state and every original Alice question-zero effect
vector are extracted with error at most
\begin{equation}
 \frac{3\cdot10^4}{\rho^8(1-q)}\sqrt{F_c(p)}.
 \label{eq:rank-independent-universal-extraction}
\end{equation}
The constant is independent of $d$, including $d=\infty$.
\end{theorem}

\begin{proof}
We first justify the countable functional. For each fixed question
pair and each fixed answer pair, only the at most two edges meeting
an answer can have nonzero cross or mismatch coefficient. At most
two marginal terms meet Alice's answer. These are the same bounds
used for the finite functional. The sum of the absolute coefficients
over all edges is therefore bounded pointwise by $14$ or $6$.
Summing against a probability distribution permits exchange of the
edge and answer sums by absolute convergence. Thus the coefficient
array equals the sum of the original completed deficits and flag
mismatches. Each summand is nonnegative. The direct sum of the ideal
two-dimensional blocks defines legitimate countable projective
measurements and gives zero for every summand. The normalized
target vector exists by the assumed square summability.

For projective strategies, the weighted edge module gives exactly
the same summable budgets as in finite rank:
\[
 \delta:=\left(\sum_j\|(P_j-Q_j)\psi\|^2\right)^{1/2}
 \leq1200\sqrt2\,\rho^{-6}\sqrt{F_c(p)},
\]
\[
 \|b\|_2\leq2100\rho^{-8}\sqrt{F_c(p)}.
\]
These follow first for finite edge subsets and then by monotone
convergence; the full budget inequality is also a direct application
of Minkowski in $\ell^2$. Lemma~\ref{lem:bounded-bob-projection-family}
gives $C=16$, while Lemma~\ref{lem:weighted-path-error} gives
$r\leq\|b\|_2/(1-q)$. Therefore
Lemma~\ref{lem:countable-bounded-polar} bounds the state and each Alice
projection-vector error by
\[
 \left(14400\sqrt2\,\rho^{-6}
              +\frac{4200\rho^{-8}}{1-q}\right)\sqrt{F_c(p)}.
\]

Countable-outcome POVMs admit local Naimark dilations. A common
dilation can be chosen for each finite family of questions. Applying
the projective argument and composing with the local embeddings
proves the state assertion. Replacing a dilated Alice projection
vector by the original POVM effect vector costs at most its single
consistency residual, hence at most $1200\rho^{-6}\sqrt{F_c(p)}$.
Since $0<\rho\leq q<1$, the sum of these constants is less than
$3\cdot10^4\rho^{-8}(1-q)^{-1}$. All maps are local and leave the
purifying system unchanged.
\end{proof}

\begin{corollary}[Geometric Schmidt coefficients]
\label{cor:geometric-infinite-self-test}
For every fixed $0<q<1$, the same bounds hold uniformly for all
finite normalized targets proportional to
$\sum_{j=0}^{d-1}q^j\lvert jj\rangle$ and for the infinite target
\[
 \psi_q=\sqrt{1-q^2}\sum_{j=0}^\infty q^j\lvert jj\rangle,
\]
with constant $3\cdot10^4q^{-8}(1-q)^{-1}$. The bounded-payoff game
has quantum value $1/2$, and its deficit is $F_c/224$. The
square-root exponent is optimal by the same flagged-product mixture
as in finite rank, because the largest squared Schmidt coefficient
of the infinite target is $1-q^2<1$.
\end{corollary}

\begin{proof}
Take $\rho=q$ in the theorem. The coefficient array and the game
conversion use only bounded coefficients and normalized countable
probability distributions, so the finite proof applies directly.
For sharpness, the all-zero deterministic strategy has the same
strictly positive first-edge deficit as in finite rank. The
purification-flag argument applies to the infinite normalized target
and gives lower error $q\sqrt t$ for mixture weight $t$.
\end{proof}

\subsection*{Infinite-dimensional targets}
The infinite-rank result uses countably many outcomes. Its bounded
number of questions does not make its answer alphabet finite.
Exact geometric-state and infinite-answer self-tests have earlier
antecedents; the conclusions established here are the displayed
single Bell functional, its explicit square-root stability, and the
uniform constant across every finite truncation and the infinite
target. No Gaussian form of the unknown state or measurements is
assumed. Under the usual number-basis identification,
$q=\tanh r$ gives the two-mode squeezed vacuum target.

\section{An exact Bob partition and direct extraction}
\label{sec:exact-bob-partition}

This section uses the edge notation of
Corollary~\ref{cor:weighted-original-edge}.  Measurements are projective
throughout; common local Naimark dilations extend the state conclusion
to arbitrary POVMs.  A spectator system is allowed in every vector
norm, and every operator acts as the identity on that system.

\begin{lemma}[Compression to an observed Bob block]
\label{lem:exact-bob-edge-partition}
On one edge, let $P=A_0^2$, $G=B_0^2$ and
$Z=h(B_0+B_1)/2$.  Define $Z'=GZG$, and split $G\mathcal H_B$ into
the nonnegative and negative spectral subspaces of its compression:
\[
 Q_+=G\boldsymbol1_{[0,\infty)}(Z'|_{G\mathcal H_B}),
 \qquad Q_-=G-Q_+.
\]
The spectral projections in this display are extended by zero on
$(I-G)\mathcal H_B$.  Then $Q_+Q_-=0$, $Q_++Q_-=G$, and
\begin{equation}\label{eq:exact-bob-edge-consistency}
 \|(P_\pm-Q_\pm)\psi\|
       \leq 2k_ZD+(2+6h)f
       \leq\frac{400L}{s^6},
\end{equation}
where $D=60L/s^4$ and $k_Z\leq3/s^2$.
\end{lemma}

\begin{proof}
The flag estimate gives $\|(P-G)\psi\|\leq f$.  The proof of
Corollary~\ref{cor:weighted-original-edge} gives
\[
 E:=\|(A_0-Z)\psi\|\leq k_ZD+2hf,
 \qquad \|Z(I-P)\psi\|\leq hf,
 \qquad \|Z\|\leq h.
\]
Since $G$ acts on Bob and $A_0^2=P$ acts on Alice,
\[
 \|(I-G)Z\psi\|
 \leq E+\|(I-G)A_0\psi\|
 \leq E+f.
\]
Also
\[
 \|GZ(I-G)\psi\|
 \leq\|Z(I-P)\psi\|+\|Z(P-G)\psi\|
 \leq2hf.
\]
Using $Z-GZG=(I-G)Z+GZ(I-G)$ therefore yields
\begin{equation}\label{eq:compressed-bob-z-error}
 \|(A_0-Z')\psi\|\leq2E+(1+2h)f.
\end{equation}

The three self-adjoint operators $A_0,G,Z'$ commute.  In their joint
spectral calculus write $a\in\{-1,0,1\}$, $p=a^2$, $g\in\{0,1\}$,
and $z'$ for their values; if $g=0$, then $z'=0$.  The definitions of
$Q_+$ and $Q_-$ give the pointwise inequalities
\[
 |\boldsymbol1_{\{a=1\}}-g\boldsymbol1_{\{z'\geq0\}}|
       \leq |a-z'|+|p-g|,
\]
\[
 |\boldsymbol1_{\{a=-1\}}-g\boldsymbol1_{\{z'<0\}}|
       \leq |a-z'|+|p-g|.
\]
For $p=g=1$, a wrong sign costs at least one in $|a-z'|$; when
$p\ne g$, the second term covers the possible error.  Integrating
these inequalities and using the triangle inequality proves
\[
 \|(P_\pm-Q_\pm)\psi\|
 \leq 2E+(2+2h)f
 \leq2k_ZD+(2+6h)f.
\]
Finally, $0<s\leq1$, $h\leq\sqrt2$, $f\leq L$ and
$2k_ZD\leq360L/s^6$.  Hence the coefficient is at most
$362+6\sqrt2<400$, proving
\eqref{eq:exact-bob-edge-consistency}.
\end{proof}

\begin{proposition}[A complete Bob partition]
\label{prop:exact-bob-partition}
For the even matching $(0,1),(2,3),\ldots$, apply
Lemma~\ref{lem:exact-bob-edge-partition} on each observed Bob
question-zero block.  Assign its positive projection to the lower
label and its negative projection to the upper label.  If the number
of outcomes is finite and odd, use Bob's original singleton outcome
projection for the final label.  The resulting family $(Q_j)_j$ is a
projective measurement.  If $P_j$ is Alice's question-zero projection,
then, for finite or countably infinite outcome sets,
\begin{equation}\label{eq:exact-bob-global-consistency}
 \delta_2:=\left(\sum_j\|(P_j-Q_j)\psi\|^2\right)^{1/2}
 \leq1700\rho^{-6}\sqrt{F_c(p)},
 \qquad \rho=\inf_{j\geq1}c_j/c_{j-1}>0.
\end{equation}
Moreover, for every even edge $e=(a,a+1)$,
\[
 Q_a+Q_{a+1}=N_{0,a}+N_{0,a+1},
\]
where $N_{0,j}$ denotes the original Bob question-zero projection.
\end{proposition}

\begin{proof}
The observed blocks $G_e=N_{0,a}+N_{0,a+1}$ are mutually orthogonal.
Splitting each inside its own range gives mutually orthogonal
projections, and their sum is the identity, with the stated singleton
when necessary.  This proves the partition and block identities.

For an odd finite number of outcomes, write $P_*,G_*$ for the two
singleton projections.  Alice's coarse family $(P_e)_e,P_*$ and
Bob's coarse family $(G_e)_e,G_*$ are both projective measurements,
and their cross-party projections commute.  For their joint outcomes,
a singleton mismatch implies a mismatch for exactly one of the
non-singleton block labels.  Thus the joint spectral calculus gives
\[
 \|(P_*-G_*)\psi\|^2
       \leq\sum_{e\mathrm{\ even}}\|(P_e-G_e)\psi\|^2
       \leq\sum_{e\mathrm{\ even}}f_e^2.
\]
Each even edge contributes two consistency errors bounded by
$400L_e/s_e^6$.  Since $s_e\geq\rho$ and
$\sum_eL_e^2\leq9F_c(p)$,
\[
 \delta_2^2
 \leq(2\cdot400^2+1)\rho^{-12}\sum_eL_e^2
 \leq1700^2\rho^{-12}F_c(p).
\]
The singleton term is absent for an even finite or countably infinite
answer set.  For countably many outcomes, apply the sum estimate to
finite subsets and pass to the monotone limit.
\end{proof}

\begin{lemma}[Extraction with two exact partitions]
\label{lem:two-exact-partitions-extraction}
Let $(P_j)_j$ and $(Q_j)_j$ be projective measurements on the two
local spaces, indexed by a finite set or by $\mathbb N_0$.  Let
$U_j,V_j$ be local unitaries and $c_j>0$, with $\sum_jc_j^2=1$.
Put
\[
 \delta_2^2=\sum_j\|(P_j-Q_j)\psi\|^2,
 \qquad
 r_2^2=\sum_j\left\|\left(U_jV_jP_j-
                    \frac{c_j}{c_0}P_0\right)\psi\right\|^2.
\]
Then the two local maps
\[
 W_A=\sum_j|j\rangle\otimes U_jP_j,
 \qquad W_B=\sum_j|j\rangle\otimes V_jQ_j
\]
are isometries.  For some unit vector $\zeta$,
\begin{equation}\label{eq:two-exact-partitions-state}
 \|W_AW_B\psi-\psi_c\otimes\zeta\|
                         \leq2(\delta_2+r_2).
\end{equation}
The same right side bounds each of the simultaneous measurement errors
\begin{align}
 \left(\sum_j\|W_AW_BP_j\psi-c_j|jj\rangle\otimes\zeta\|^2
                                                    \right)^{1/2},
                         \label{eq:exact-partition-alice-measurement}\\
 \left(\sum_j\|W_AW_BQ_j\psi-c_j|jj\rangle\otimes\zeta\|^2
                                                    \right)^{1/2}.
                         \label{eq:exact-partition-bob-measurement}
\end{align}
\end{lemma}

\begin{proof}
Completeness and orthogonality give $W_A^*W_A=W_B^*W_B=I$; in the
countable case the displayed sums define isometries by convergence in
the Hilbert direct sums.  Replace $Q_j\psi$ by $P_j\psi$ in the
two-party output.  Orthogonality of the output labels, followed by
completeness of Alice's partition, gives the exact squared cost
\[
 \sum_{i,j}\|P_i(Q_j-P_j)\psi\|^2
                         =\sum_j\|(Q_j-P_j)\psi\|^2.
\]
The replacement removes all off-diagonal output labels.  The route
residuals then bound the distance to
$\psi_c\otimes P_0\psi/c_0$ by $\delta_2+r_2$.
Normalizing its second factor costs at most the same amount.  If it is
zero, then $\delta_2+r_2\geq1$, and any unit $\zeta$ proves the stated
bound.  Finally,
\[
 W_AP_j=(|j\rangle\langle j|\otimes I)W_A,
 \qquad W_BQ_j=(|j\rangle\langle j|\otimes I)W_B.
\]
Applying each of these orthogonal output partitions to the state error
proves the two simultaneous estimates.
\end{proof}

Define the weighted prefix operator on edge sequences by
\begin{equation}\label{eq:weighted-prefix-operator-exact-partition}
 (K_cb)_0=0,\qquad
 (K_cb)_j=\sum_{e=1}^j\frac{c_j}{c_e}b_e,
 \qquad \kappa_c=\|K_c\|_{\ell^2\to\ell^2}.
\end{equation}
In finite rank, $\kappa_c\leq\sqrt{d(d-1)/2}$.  If every adjacent
ratio is at most $q<1$, including in infinite rank, then
$\kappa_c\leq(1-q)^{-1}$ by the norm bound for convolution with
$(1,q,q^2,\ldots)$.

\begin{corollary}[Direct state and block-measurement bounds]
\label{cor:exact-partition-weighted-extraction}
For the path functional, suppose $\rho>0$ and $\kappa_c<\infty$.
There are local isometries, obtained directly from the two exact
partitions, for which the state error is at most
\begin{equation}\label{eq:exact-partition-profile-bound}
 \left(3400\rho^{-6}+4200\kappa_c\rho^{-8}\right)
                                        \sqrt{F_c(p)}.
\end{equation}
For projective measurements, the same bound holds simultaneously for
Alice's question-zero outcomes, for the constructed Bob partition,
and for the observed Bob question-zero measurement coarsened into
its even matching blocks and possible singleton.  This holds for
finite and countably infinite outcome sets.  In particular, adjacent
ratios in $[\rho,q]$ with $q<1$ give the dimension-independent bound
\[
 \left(3400\rho^{-6}
              +\frac{4200\rho^{-8}}{1-q}\right)\sqrt{F_c(p)}.
\]
\end{corollary}

\begin{proof}
Use the original edge unitaries from
Corollary~\ref{cor:weighted-original-edge}.  If $b_e$ is the edge
route residual, then $\|b\|_2\leq2100\rho^{-8}\sqrt{F_c(p)}$.
Take their ordered prefix products, so that
$U^{(j)}=U^{(j-1)}U_e$ and $V^{(j)}=V^{(j-1)}V_e$ for
$e=(j-1,j)$.  Telescoping with the actual Schmidt ratios gives
\[
 r_j\leq\sum_{e=1}^j(c_j/c_e)b_e,
 \qquad r_2\leq2100\kappa_c\rho^{-8}\sqrt{F_c(p)}.
\]
Combine this with Proposition~\ref{prop:exact-bob-partition} and
Lemma~\ref{lem:two-exact-partitions-extraction}.
The simultaneous coarse Bob bound follows by applying the orthogonal
coarse output partition to the state error, since each observed block
equals the sum of its two constructed projections.  The convolution
bound gives the last assertion.  For arbitrary POVMs, compose the
local extraction isometries with common Naimark isometries to obtain
the stated state bound; the simultaneous measurement assertions above
are for the projective strategy.
\end{proof}

\section{Simultaneous certification of Bob's first measurement}
\label{sec:original-bob-measurement}

We use the exact partitions of Section~\ref{sec:exact-bob-partition}.
The additional regularization below makes the adjacent Bob unitaries
exchange their two outcome subspaces exactly.  This permits an exact
intertwining identity for the extraction map and gives a simultaneous
estimate for every outcome of the observed Bob question-zero POVM.

\begin{lemma}[An exact swap from a compression]
\label{lem:exact-compressed-swap}
Let $Q_+,Q_-$ be orthogonal projections and let $V$ be a reflection.
For a vector $\psi$, possibly with spectator factors, put
\[
 \ell_- =\|(I-Q_+)VQ_-\psi\|,
 \qquad \ell_+ =\|(I-Q_-)VQ_+\psi\|.
\]
After enlarging the two outcome spaces by zero-state summands, there
is a reflection $T$ which exchanges their enlarged ranges, is the
identity on their orthogonal complement, and satisfies
\[
 \|(T-V)Q_-\psi\|\leq2\ell_-,
 \qquad \|(T-V)Q_+\psi\|\leq2\ell_+.
\]
For a finite or countable family of pairs taken from one projective
measurement, all such reflections can be constructed on one common
enlargement, preserving the enlarged outcome partition.
\end{lemma}

\begin{proof}
Let $C=Q_+VQ_-$, regarded as a contraction from $Q_-\mathcal H$ to
$Q_+\mathcal H$.  On the original minus space,
\[
 I-C^*C=Q_-V(I-Q_+)VQ_-,
 \qquad \|(I-C^*C)Q_-\psi\|\leq\ell_-.
\]
Similarly, $\|(I-CC^*)Q_+\psi\|\leq\ell_+$.
Complete the polar partial isometry of $C$ to a unitary $J$ between
enlargements of the two spaces.  Then, on the original spaces,
$C=J\sqrt{C^*C}$ and $C^*=J^*\sqrt{CC^*}$.
Functional calculus with $|1-\sqrt t|\leq|1-t|$ for $0\leq t\leq1$
gives
\[
 \|(J-C)Q_-\psi\|\leq\ell_-,
 \qquad \|(J^*-C^*)Q_+\psi\|\leq\ell_+.
\]
Define $T$ by $J$ on the minus space and $J^*$ on the plus space,
with the identity on the complement.  The other error on the minus
space is $\|(C-V)Q_-\psi\|=\ell_-$, and similarly on the plus
space.  The triangle inequality proves the asserted bounds.

For the common enlargement, adjoin to every outcome range a copy of
an infinite-dimensional Hilbert space whose Hilbert dimension is at
least that of the original local space.  Extend each original
compression by zero on the added summands.  Its polar initial and
final complements now have equal Hilbert dimension, so its polar
partial isometry extends to a unitary between the two enlarged ranges.
This construction can be made independently for each of the finite
or countably many pairs.  All original vectors have zero added
components, so their residuals are unchanged.
\end{proof}

\begin{lemma}[Exact Bob swaps with the observed error budget]
\label{lem:exact-bob-swaps-budget}
On edge $e=(j-1,j)$, let $q_e=c_j/c_{j-1}$, let $U_e,V_e$ be the
original edge unitaries, and put
\[
 b_e=\|(U_eV_eP_j-q_eP_{j-1})\psi\|,
 \qquad \delta_j=\|(P_j-Q_j)\psi\|.
\]
There are reflections $T_e$ which exchange the enlarged Bob outcome
ranges $Q_{j-1}$ and $Q_j$ exactly and are the identity elsewhere,
such that
\begin{equation}\label{eq:exact-bob-swap-route-budget}
 b'_e:=\|(U_eT_eP_j-q_eP_{j-1})\psi\|
       \leq3b_e+2q_e\delta_{j-1}+4\delta_j.
\end{equation}
Consequently,
\begin{equation}\label{eq:exact-bob-swap-global-budget}
 \|b'\|_2
 \leq\left(6300\rho^{-8}+10200\rho^{-6}\right)\sqrt{F_c(p)}.
\end{equation}
\end{lemma}

\begin{proof}
The original route inequality, consistency, and cross-party
commutation imply
\[
 \|(I-Q_{j-1})V_eQ_j\psi\|
       \leq b_e+q_e\delta_{j-1}+\delta_j=:\ell_-.
\]
Since $U_e,V_e$ are commuting reflections, the same route inequality
after applying $U_eV_e/q_e$ gives the reverse route error $b_e/q_e$.
Thus
\[
 \|(I-Q_j)V_eQ_{j-1}\psi\|
       \leq b_e/q_e+\delta_j/q_e+\delta_{j-1}=:\ell_+.
\]
Apply Lemma~\ref{lem:exact-compressed-swap}.  Since
$\|T_e-V_e\|\leq2$,
\[
 \|(T_e-V_e)P_j\psi\|
 \leq2\ell_-+2\delta_j
 \leq2b_e+2q_e\delta_{j-1}+4\delta_j.
\]
Adding the original route error proves
\eqref{eq:exact-bob-swap-route-budget}.  Sum in $\ell^2$, use
$q_e\leq1$, $\|b\|_2\leq2100\rho^{-8}\sqrt{F_c(p)}$ and
$\|\delta\|_2\leq1700\rho^{-6}\sqrt{F_c(p)}$, and obtain
\eqref{eq:exact-bob-swap-global-budget}.
\end{proof}

\begin{theorem}[Simultaneous original Bob measurement certification]
\label{thm:simultaneous-original-bob-measurement}
For the path functional, assume $\rho>0$ and $\kappa_c<\infty$, with
$\kappa_c$ as in
\eqref{eq:weighted-prefix-operator-exact-partition}.  The outcome set
may be finite or countably infinite.  Define
\[
 C_c=3400\rho^{-6}
          +\kappa_c\left(12600\rho^{-8}+20400\rho^{-6}\right).
\]
For an arbitrary spatial strategy with arbitrary local POVMs and
purification $\psi$, there are local isometries $W_A,W_B$ and a unit
vector $\zeta$ such that
\begin{equation}\label{eq:exact-swap-state-bound}
 \|W_AW_B\psi-\psi_c\otimes\zeta\|
                      \leq C_c\sqrt{F_c(p)}.
\end{equation}
Let $N_{0,j}$ be Bob's original question-zero POVM effects, and let
$\mathsf N_{0,j}$ be the prescribed ideal projectors on the target
space.  The same maps satisfy
\begin{equation}\label{eq:simultaneous-original-bob-bound}
 \left(\sum_j\left\|W_AW_BN_{0,j}\psi
  -\bigl((I\otimes\mathsf N_{0,j})\psi_c\bigr)\otimes\zeta
                  \right\|^2\right)^{1/2}
 \leq\left(C_c+21000\rho^{-8}\right)\sqrt{F_c(p)}.
\end{equation}
For Alice's original question-zero effects $M_{0,j}$, one also has
\begin{equation}\label{eq:simultaneous-original-alice-bound}
 \left(\sum_j\|W_AW_BM_{0,j}\psi
             -c_j|jj\rangle\otimes\zeta\|^2\right)^{1/2}
 \leq\left(C_c+1700\rho^{-6}\right)\sqrt{F_c(p)}.
\end{equation}
All operators in the vector formulas act as the identity on the
purifying system.  If the original measurements are projective, the
additional constants in the last two inequalities may be replaced by
$16000\rho^{-8}$ and zero, respectively.
\end{theorem}

\begin{proof}
First consider projective measurements.  Use the exact partitions and
the common enlargement of Lemma~\ref{lem:exact-bob-swaps-budget}.
Form the prefix products of the original Alice unitaries $U_e$ and
the exact Bob swaps $T_e$.  By
\eqref{eq:exact-bob-swap-global-budget}, weighted telescoping gives
\[
 r_2\leq\kappa_c
       (6300\rho^{-8}+10200\rho^{-6})\sqrt{F_c(p)}.
\]
Lemma~\ref{lem:two-exact-partitions-extraction} gives
\eqref{eq:exact-swap-state-bound} and the simultaneous Alice-projector
bound with constant $C_c$.

Write $V^{(j)}=T_1\cdots T_j$ for the Bob prefix product.  Since
$T_e$ exchanges precisely $Q_{j-1},Q_j$, the map
$W_B=\sum_j|j\rangle\otimes V^{(j)}Q_j$ obeys
\begin{equation}\label{eq:exact-bob-swap-intertwining}
 W_BT_e=(\mathsf X_e+I-\mathsf P_e)W_B,
 \qquad W_BQ_j=|j\rangle\langle j|W_B,
\end{equation}
where $\mathsf P_e$ is the target projection onto labels $j-1,j$ and
$\mathsf X_e$ exchanges these two labels.
Indeed, the two relevant identities are
$V^{(j-1)}T_e=V^{(j)}$ and $V^{(j)}T_e=V^{(j-1)}$;
all other outcome ranges are fixed by $T_e$.

Fix an even matching edge, suppress its subscript, and write its
ratio as $q$.  Its two consistency errors obey
$\delta_\pm\leq400L/s^6$.  The original edge estimates give
\[
 \ell_-\leq1500L/s^8,
 \qquad \ell_+\leq1500L/(qs^8).
\]
Let $G=B_0^2$, $P=A_0^2$, $Z=h(B_0+B_1)/2$ and
$X=h(B_0-B_1)/(2s)$.  The bounds for $Z$ and the two consistency
errors give
\begin{equation}\label{eq:measurement-z-diagonal-error}
 \|(Z-(Q_+-Q_-))\psi\|\leq1000L/s^6.
\end{equation}
Here the added zero-state summands do not change either side.

For clarity, the rounding estimate needed for $X$ holds on the whole
original Alice block.  Equation~\eqref{eq:partial-xy-square-identity}
and the same estimate used for $P_-$ give
\[
 \|(X^2-I)P\psi\|
 \leq8D/s^4+6f/s^2\leq486L/s^8.
\]
Thus, for $V=\operatorname{sign}X$,
$\|(X-V)P\psi\|\leq486L/s^8$.
Also $\|X(I-P)\psi\|\leq hf/s$, $\|(P-G)\psi\|\leq f$, and
$\|X\|\leq h/s$.  Replacing $P$ with $G$ and then using the two
swap errors proves
\begin{align}
 \|(X-T(Q_++Q_-))\psi\|
 &\leq486L/s^8+(3h/s+1)f+2\ell_-+2\ell_+\notag\\
 &\leq6500L/(qs^8).
                         \label{eq:measurement-x-swap-error}
\end{align}
In this calculation the original $G\psi$ equals
$(Q_++Q_-)\psi$ even after enlargement.
The first line follows by writing $X\psi=X(I-G)\psi+XG\psi$,
estimating $\|X(I-G)\psi\|\leq2hf/s$, and bounding
$\|(X-V)G\psi\|$ by its bound on $P\psi$ plus $(h/s+1)f$.

Since $B_0=(Z+sX)/h$, equations
\eqref{eq:measurement-z-diagonal-error} and
\eqref{eq:measurement-x-swap-error} imply
\begin{equation}\label{eq:measurement-bob-axis-error}
 \left\|\left(B_0-
       \frac{Q_+-Q_-+sT(Q_++Q_-)}h\right)\psi\right\|
       \leq\frac{7500L}{qs^7}
       \leq7500\rho^{-8}L.
\end{equation}
The operator in the second term is an exact tilted axis on the two
constructed ranges.  By \eqref{eq:exact-bob-swap-intertwining}, its
image is the prescribed target axis.  The observed outcome
projections are $(G\pm B_0)/2$, while the two constructed ideal
projections are obtained by the same formula from this exact axis
and $Q_++Q_-$.  Their coarse block vectors agree on $\psi$.
Consequently the squared two-outcome vector error is half the square
of the axis error in \eqref{eq:measurement-bob-axis-error}.
Summing over the even matching, and using
$\|L\|_2\leq3\sqrt{F_c(p)}$, gives an internal measurement error at
most $16000\rho^{-8}\sqrt{F_c(p)}$.
The odd finite singleton has zero internal error.
Applying the ideal projective measurement to the state error costs
at most $C_c\sqrt{F_c(p)}$ in the simultaneous norm.
This proves the stated projective Bob bound.

It remains to transfer the measurement-vector statements through
common Naimark dilations.  We give the Bob argument explicitly.
On an even edge, define the Alice operator
\[
 R_X=U(qP_++q^{-1}P_-),
 \qquad R_B=(A_0+sR_X)/h,
 \qquad R_\pm=(P\pm R_B)/2.
\]
These need not be projections; their role is to act on the opposite
party.  The forward and reverse route inequalities give
\[
 \|VP\psi-R_X\psi\|\leq(1+q^{-1})b.
\]
Combining this with the bound for $(X-V)P\psi$ and
$\|X(I-P)\psi\|\leq hf/s$ yields
\[
 \|(X-R_X)\psi\|\leq1900L/(qs^8),
 \qquad \|(B_0-R_B)\psi\|\leq2100L/(qs^7).
\]
The observed projection $N_{0,\pm}=(G\pm B_0)/2$ therefore satisfies
\[
 \|(N_{0,\pm}-R_\pm)\psi\|\leq1100\rho^{-8}L.
\]
Summing the two errors per even edge gives an $\ell^2$ bound at
most $4700\rho^{-8}\sqrt{F_c(p)}$.
If there is an unmatched singleton, use its Alice singleton
projection as the opposite-party operator; its consistency error is
bounded by the even-edge flag norm as in
Proposition~\ref{prop:exact-bob-partition}.
The total opposite-party bound is consequently at most
$5000\rho^{-8}\sqrt{F_c(p)}$.

Let $J_B$ be Bob's Naimark isometry, $\Pi_j$ the dilated
question-zero projection, and $N_{0,j}=J_B^*\Pi_jJ_B$ the original
effect.  Any Alice operator $R_j$ commutes with $J_BJ_B^*$, so
\[
 (I-J_BJ_B^*)\Pi_jJ_B\psi
   =(I-J_BJ_B^*)(\Pi_j-R_j)J_B\psi.
\]
The norm of the left side is exactly the cost of replacing
$\Pi_jJ_B\psi$ by $J_BN_{0,j}\psi$.
The simultaneous bound just proved therefore adds at most
$5000\rho^{-8}\sqrt{F_c(p)}$ to the projective Bob estimate.
For Alice's original effects, use the constructed Bob $Q_j$ as the
opposite-party operators; the corresponding simultaneous cost is
$\delta_2\leq1700\rho^{-6}\sqrt{F_c(p)}$.
Compose the extraction isometries with both Naimark isometries.
This proves \eqref{eq:simultaneous-original-bob-bound} and
\eqref{eq:simultaneous-original-alice-bound} while preserving the
state bound and the untouched spectator.
All sums in the countable case are controlled by the displayed
$\ell^2$ budgets and converge by taking finite subsets and monotone
limits.
\end{proof}

\begin{corollary}[Exact original measurements for every countable target]
\label{cor:exact-countable-original-measurements}
For every positive nonincreasing normalized countable Schmidt
sequence, zero deficit in the path functional certifies the state
and both original question-zero measurements simultaneously:
\[
 W_AW_B\psi=\psi_c\otimes\zeta,
 \qquad
 W_AW_BM_{0,j}\psi=c_j|jj\rangle\otimes\zeta,
\]
\[
 W_AW_BN_{0,j}\psi
   =((I\otimes\mathsf N_{0,j})\psi_c)\otimes\zeta
 \qquad(j\geq0).
\]
The statements hold for arbitrary original POVMs and an untouched
purification. No uniform adjacent-ratio bound or boundedness of
$K_c$ is required for this exact conclusion.
\end{corollary}

\begin{proof}
In a common local projective dilation, every completed edge deficit
and flag discrepancy vanishes. Each fixed edge has a strictly
positive angle, so all its consistency, route and rounding errors
are exactly zero. The compression construction gives an exact Bob
partition, and the common enlargement supplies the exact swaps of
Lemma~\ref{lem:exact-bob-swaps-budget}. Each finite prefix has zero
route residual. Thus the two exact partitions have
$\delta_2=r_2=0$, even if the corresponding weighted prefix operator
is unbounded on general sequences. The countable analysis maps of
Lemma~\ref{lem:two-exact-partitions-extraction} extract the state
exactly.

On each even edge, the original Bob coordinate, rounding and
opposite-party mirror estimates in
Theorem~\ref{thm:simultaneous-original-bob-measurement} also have
zero right side. Exact swap intertwining therefore gives its two
original outcome vectors exactly. Alice's original projections
intertwine their extracted labels. Finally, every individual
Naimark leakage is zero by the same opposite-party mirror identity.
Composing the two isometries with the original embeddings proves
the stated original-effect-vector equalities. All countably many
equalities are pointwise equalities of vectors under the same
isometries; their simultaneous squared-error sum is zero.
\end{proof}

\section{Sharp dimension dependence for the path Bell functional}
\label{sec:sharp-path-dimension}

This section concerns the explicit path functional $F_c$ above. All
statements use its original ideal measurements. They therefore provide
lower bounds over the full class of allowed strategies.

\begin{lemma}[The quadratic form on Schmidt-diagonal vectors]
\label{lem:path-bell-dirichlet-form}
Let $c_0\geq\cdots\geq c_{d-1}>0$ be normalized, put
$r_j=c_j/c_{j-1}$, and use the ideal measurements for $F_c$.
For any normalized vector $\psi_a=\sum_{j=0}^{d-1}a_j\lvert jj\rangle$,
with complex coefficients allowed, its deficit is
\[
 F_c(\psi_a)=\sum_{j=1}^{d-1}
 \frac{4\lvert a_j-r_ja_{j-1}\rvert^2}
 {\sqrt{1+6r_j^2+r_j^4}}.
\]
The same formula holds for countably infinite normalized sequences,
with its nonnegative series interpreted monotonically.
\end{lemma}

\begin{proof}
Every flag mismatch vanishes on a Schmidt-diagonal vector. On an
inactive edge, the completed observables act on the auxiliary ideal
pair, so the completed deficit vanishes. On the span of
$\lvert j-1,j-1\rangle,\lvert jj\rangle$, write
$s=2r_j/(1+r_j^2)$, $c=(1-r_j^2)/(1+r_j^2)$,
$h=\sqrt{1+s^2}$ and $\alpha=2c/h$, $\beta=4/h$.
The ideal tilted expression is
$\alpha Z_A+(2/h)Z_AZ_B+(2s/h)X_AX_B$.
Consequently its deficit matrix on this span is
\[
 \begin{pmatrix}2(1-c)/h&-2s/h\\-2s/h&2(1+c)/h\end{pmatrix}
 =\frac4{\sqrt{1+6r_j^2+r_j^4}}
   \begin{pmatrix}r_j^2&-r_j\\-r_j&1\end{pmatrix}.
\]
Taking its quadratic form and adding all edges gives the formula.
For an infinite sequence the same calculation holds on each edge;
the definition as a sum of nonnegative completed deficits gives
the assertion by monotone convergence. The series is finite, since
$r_j\leq1$ and $\sum_j|a_j-r_ja_{j-1}|^2\leq4$.
\end{proof}

For the maximally entangled target
$\Phi_d=d^{-1/2}\sum_{j=0}^{d-1}\lvert jj\rangle$, denote its
functional by $F_d$. The lemma gives
\begin{equation}
 F_d(\psi_a)=\sqrt2\sum_{j=0}^{d-2}|a_{j+1}-a_j|^2.
 \label{eq:uniform-path-dirichlet}
\end{equation}

For a strategy with a chosen purification $\psi$, define its extraction
error to be the infimum of
$\|(W_A\otimes W_B\otimes I_E)\psi-\Phi_d\otimes\zeta\|$
over local isometries and unit junk vectors. Let $\omega_d(\varepsilon)$
be the supremum of that error over strategies with
$F_d\leq\varepsilon$.

\begin{theorem}[Optimal order in dimension and deficit]
\label{thm:sharp-path-dimension}
For all $d\geq2$ and all $\varepsilon\geq0$,
\[
 \frac15\min\{1,d\sqrt\varepsilon\}
 \ \leq\ \omega_d(\varepsilon)
 \ \leq\ 10^4\min\{1,d\sqrt\varepsilon\}.
\]
In particular, if every strategy satisfies a bound
$K_d\sqrt{F_d}$ for its extraction error, then
\[
 K_d\geq\sqrt{\frac{d(d+1)}{12\sqrt2}}.
\]
Thus the linear dependence on $d$ in the universal finite theorem
is optimal for this family of Bell functionals.
\end{theorem}

\begin{proof}
The upper bound follows from the universal finite theorem with
$\rho=1$, together with the bound two for the distance between unit
vectors. For the lower bound, set
\[
 z_j=\frac{d-1-2j}{d-1},\qquad
 A_d=\frac{d+1}{3(d-1)},\qquad
 a_j(t)=\frac{1+tz_j}{\sqrt{d(1+A_dt^2)}}
       \quad(0\leq t\leq\tfrac12).
\]
These coefficients are positive and nonincreasing. Direct summation
gives $\sum_jz_j=0$ and $\sum_jz_j^2=dA_d$, so $a(t)$ is
normalized. Equation~\eqref{eq:uniform-path-dirichlet} yields
\begin{equation}
 F_d(\psi_{a(t)})=
 \frac{4\sqrt2\,t^2}{d(d-1)(1+A_dt^2)}.
 \label{eq:sharp-path-witness-deficit}
\end{equation}

We next bound every possible local extraction. Local isometries
preserve the nonzero Schmidt coefficients $a_j(t)$. If the unit
junk vector has Schmidt coefficients $b_0\geq b_1\geq\cdots$,
then the largest $d$ Schmidt coefficients of $\Phi_d\otimes\zeta$
all equal $b_0/\sqrt d$. The Schmidt overlap inequality therefore
gives
\[
 |\langle W_AW_B\psi_{a(t)},\Phi_d\otimes\zeta\rangle|
 \leq\frac{b_0}{\sqrt d}\sum_j a_j(t)
 \leq\frac1{\sqrt{1+A_dt^2}}.
\]
For completeness, this overlap inequality follows by representing
the two bipartite vectors as Hilbert--Schmidt operators and applying
the singular-value trace inequality to one operator of rank $d$.
It remains valid when the junk spaces are infinite dimensional,
by finite-rank approximation. The last bound is attained with
product junk and the original Schmidt bases. Thus the exact least
vector distance of this witness is
\[
 \left(2-\frac2{\sqrt{1+A_dt^2}}\right)^{1/2}.
\]
Its square is at least
\[
 1-\frac1{1+A_dt^2}
 =\frac{A_dt^2}{1+A_dt^2}
 =\frac{d(d+1)}{12\sqrt2}F_d(\psi_{a(t)}).
\]
Letting $t$ tend to zero proves the asserted necessary bound on
$K_d$.

At $t=1/2$ the deficit is
$\varepsilon_*=12\sqrt2/[d(13d-11)]$, and the extraction error
is at least $\sqrt{(d+1)/(13d-11)}\geq1/\sqrt{13}$.
For $0\leq\varepsilon\leq\varepsilon_*$, the continuous strictly
increasing function in~\eqref{eq:sharp-path-witness-deficit} takes
the value $\varepsilon$; use that witness and the preceding bound.
For $\varepsilon\geq\varepsilon_*$ use $t=1/2$.
Since $1/\sqrt{12\sqrt2}>1/5$ and $1/\sqrt{13}>1/5$,
these two cases give the displayed lower bound for every
$\varepsilon$.
\end{proof}

The theorem identifies the optimal order for the specified path
functional. Other Bell families can have different dependence on
dimension. The lower-bound strategies here are pure, finite
dimensional, and use exactly the target's ideal measurements.

\section{Exact countable self-testing need not be robust in its Bell score}

This section concerns the countable-answer path functional $F_c$ defined
in the preceding universal construction. The exact self-testing theorem
holds for every positive square-summable Schmidt sequence. Its
rank-independent robustness hypothesis excludes a real obstruction.

\begin{lemma}[Extraction from maximally entangled states]
\label{lem:maxent-target-fidelity-envelope}
Let $c_0\geq c_1\geq\cdots>0$ satisfy $\sum_i c_i^2=1$, and put
\[
 C_m=\sum_{i=0}^{m-1}c_i,
 \qquad M_c=\sup_{m\geq1}\frac{C_m^2}{m}.
\]
If the sequence has infinitely many terms, then $M_c<1$.
For every $R\geq1$, every pair of local isometries, and every unit
junk vector $\zeta$, one has
\[
 \left|\left\langle\psi_c\otimes\zeta,
            (W_A\otimes W_B)\Phi_R\right\rangle\right|^2
 \leq M_c,
 \qquad
 \Phi_R=R^{-1/2}\sum_{i=0}^{R-1}|ii\rangle.
\]
The supremum of the obtainable target fidelity over all $R$ and all
product local channels is exactly $M_c$.
\end{lemma}

\begin{proof}
For every fixed $m$, Cauchy--Schwarz gives
$C_m^2/m\leq\sum_{i<m}c_i^2<1$. Moreover, $C_m/\sqrt m\to0$.
Indeed, for any fixed $k<m$,
\[
 \frac{C_m}{\sqrt m}
 \leq\frac{C_k}{\sqrt m}
       +\left(\sum_{i\geq k}c_i^2\right)^{1/2}.
\]
First let $m\to\infty$ and then $k\to\infty$. The supremum defining
$M_c$ is consequently a maximum over a finite set of indices, and
is strictly below one.

Let $(b_j)_j$ be the Schmidt coefficients of $\zeta$. The Schmidt
coefficients of $\psi_c\otimes\zeta$ are the products $c_i b_j$.
The Schmidt variational principle bounds its overlap with any
rank-$R$ maximally entangled vector by $R^{-1/2}$ times the sum of
the $R$ largest such products. This principle follows from the
variational characterization of the sum of the first $R$ singular
values of the coefficient operator; the infinite-dimensional case
follows by finite-rank approximation of that Hilbert--Schmidt
operator.

In a set of $R$ selected products let $m_j$ be the number selected
from column $j$, so that $\sum_jm_j=R$. Since the $c_i$ decrease,
their sum is at most $\sum_j b_j C_{m_j}$, with $C_0=0$.
Therefore
\[
 \frac1{\sqrt R}\sum_j b_j C_{m_j}
 \leq\left(\frac1R\sum_j C_{m_j}^2\right)^{1/2}
 \leq\sqrt{M_c}.
\]
Local isometries preserve the nonzero Schmidt coefficients of
$\Phi_R$, proving the overlap bound.

For product local channels, take local Stinespring isometries and
retain their environments as junk. The target fidelity after
discarding that junk is the supremum of the squared overlap with
$\psi_c\otimes\zeta$ over unit junk vectors, so the same bound
applies. Conversely, a maximally entangled state of rank $m$, placed
on the first $m$ target basis vectors, has target fidelity
$C_m^2/m$. Taking the supremum gives equality.
\end{proof}

\begin{lemma}[The path deficit on diagonal vectors]
\label{lem:diagonal-path-energy}
Use the ideal path measurements for a target $c$, and let
$\psi_x=\sum_jx_j|jj\rangle$ be any normalized vector of finite
support. For edge $j=(j-1,j)$ put
$\theta_j=\arctan(c_j/c_{j-1})$ and
$h_j=\sqrt{1+\sin^2(2\theta_j)}$. Then
\[
 F_c(\psi_x)=
 \sum_{j\geq1}\frac4{h_j}
       \left|\sin\theta_j\,x_{j-1}
                     -\cos\theta_j\,x_j\right|^2.
\]
Every flag mismatch is zero.
\end{lemma}

\begin{proof}
The support of each ideal two-dimensional block is the same
computational projection for its two settings on either party.
Consequently the flags agree on every diagonal vector. On the
common inactive component the completed observables are the ideal
auxiliary observables and their completed deficit is zero.

Write $s=\sin2\theta$, $t=\cos2\theta$ and
$h=\sqrt{1+s^2}$ on one active edge. The ideal reflections are
$A_0=Z$, $A_1=X$, $B_0=(Z+sX)/h$ and
$B_1=(Z-sX)/h$, with $\alpha=2t/h$ and $\beta=4/h$.
On the vector $a|00\rangle+b|11\rangle$, the deficit is
\begin{align*}
 &\beta(|a|^2+|b|^2)
   -\alpha(|a|^2-|b|^2)
   -\frac2h(|a|^2+|b|^2)-\frac{4s}h\operatorname{Re}(\bar a b)\\
 &\qquad=\frac2h\{(1-t)|a|^2+(1+t)|b|^2
                                   -2s\operatorname{Re}(\bar a b)\}\\
 &\qquad=\frac4h|\sin\theta\,a-\cos\theta\,b|^2.
\end{align*}
Summing the active edges gives the formula. For finite support only
finitely many edges contribute, so no limiting interchange is
needed.
\end{proof}

\begin{theorem}[Failure of score robustness when tail ratios tend to one]
\label{thm:countable-path-robustness-failure}
Let $c$ be an infinite positive normalized nonincreasing Schmidt
sequence such that $c_j/c_{j-1}\to1$. Its path Bell functional
exactly self-tests $\psi_c$, but there is no function
$g(\varepsilon)\to0$ that bounds the local extraction error of every
strategy with $F_c\leq\varepsilon$.

More precisely, for every $N,R\geq1$ there is an $R$-dimensional
maximally entangled strategy with countable-output POVMs satisfying
\[
 F_c\leq\frac8R+
     4\sup_{j>N}\left(1-\frac{c_j}{c_{j-1}}\right)^2.
\]
For every such maximally entangled strategy, all local extraction
isometries and every unit junk vector obey
\[
 \|(W_A\otimes W_B)\Phi_R-\psi_c\otimes\zeta\|
 \geq\sqrt{2(1-\sqrt{M_c})}>0.
\]
Even arbitrary product local channels have target fidelity at most
$M_c<1$. Each measurement of the finite-dimensional strategy has at
most $R+2$ nonzero effects.
\end{theorem}

\begin{proof}
Place $\Phi_R$ on the computational window
$N,N+1,\ldots,N+R-1$ and use the ideal path measurements for $c$.
Both boundary edges together contribute at most $8/R$ to the
preceding formula. On an interior edge with
$r_j=c_j/c_{j-1}$, the contribution is
\[
 \frac4{Rh_j}\frac{(1-r_j)^2}{1+r_j^2}
 \leq\frac4R(1-r_j)^2.
\]
There are $R-1$ interior edges, which proves the displayed budget.
Compress every ideal local PVM to this $R$-dimensional window. The
compressed effects form a POVM with the same probabilities on
$\Phi_R$. Each matching can meet at most two adjacent labels
outside the window, so at most $R+2$ effects are nonzero.

Choose $N\to\infty$ and $R\to\infty$. The ratio assumption makes
the deficit tend to zero. The previous lemma supplies the uniform
overlap bound. For unit vectors the squared norm of their difference
is $2-2\operatorname{Re}$ of their inner product, yielding the
strictly positive extraction lower bound. The exact zero-deficit
theorem for this same $F_c$ still applies to the target itself.
The product-channel statement follows from the same lemma.
\end{proof}

The construction concerns robustness from the single Bell score.
The window correlations do not converge to the target's complete
correlation table: their computational-output probability escapes
to arbitrarily large labels. The theorem therefore leaves intact
any stronger criterion which also controls that full probability
distribution.

For example, every normalized spectrum $c_j\propto(j+1)^{-p}$ with
$p>1/2$ has this obstruction. The same holds for any other positive
square-summable sequence with consecutive ratios tending to one.
The uniform geometric estimate proved earlier uses a strict upper
ratio bound and is compatible with this result.

\subsection{A criterion for robustness of the countable path}

\begin{theorem}\label{thm:path-criterion}
For a positive nonincreasing infinite Schmidt sequence of norm one, the following are equivalent.
\begin{enumerate}
\item The state extraction error for $F_c\le\varepsilon$ tends uniformly to zero as $\varepsilon\downarrow0$.
\item $\kappa_c<\infty$.
\item There exist an integer $m\ge1$ and $q<1$ such that $c_{j+m}\le q c_j$ for every $j\ge0$.
\end{enumerate}
Under these conditions the state and each original Alice question-zero effect vector have extraction error $O((1+\kappa_c)\varepsilon^{1/18})$ with an absolute implied constant. If the consecutive ratios are bounded below by a positive number, the exponent improves to $1/2$.
\end{theorem}
\begin{proof}
The third condition bounds the norm of the $k$th subdiagonal of $K_c$ by $q^{\lfloor k/m\rfloor}$, hence $\kappa_c\le m/(1-q)$. If the condition fails, for each $R\ge2$ take $N$ with $c_{N+R}/c_N>1-1/R$. Every intermediate ratio exceeds $1-1/R$. The column starting at $N+1$ has norm at least $(1-1/R)\sqrt R$, so $K_c$ is unbounded. The window construction of Theorem~\ref{thm:countable-path-robustness-failure} has score at most $8/R+4/R^2$ on this window, while the fidelity obstruction is independent of $R$. This proves necessity.

For sufficiency the difficulty is a small ratio $r_j=c_j/c_{j-1}$. Dividing by a power of it in every edge bound would make the sum unusable. We instead show that a small tilt angle forces little mass on its second outcome. Work after projective dilation. Write $P_i$ for Alice's computational projections and $p_i=\|P_i\psi\|^2$. For edge $e=(j-1,j)$ set $P=p_{j-1}+p_j$, $z=p_{j-1}-p_j$, and let $C_e$ be the observed signed CHSH sum of $t_e(a)t_e(b)$, without the tilt. For any trial tilt $0\le\alpha<2$ write $\Delta_e(\alpha)$ for the same completed deficit with the corresponding trial ideal pair. Uniformly,
\[
 \Delta_e(\alpha)=\beta(\alpha)P-\alpha z-C_e+O(M_e),
 \qquad \beta(\alpha)=\sqrt{8+2\alpha^2}.
\]
Indeed the coefficient vanishes on double inactivity. On double activity the cross term is the ideal correlator minus the observed signed product, with the CHSH sign applied to both. At each pair of settings the probability of double activity differs from $P$ by at most $2M_e$, by comparison through Bob's flag and nonsignalling. Single activity costs $O(M_e)$ in total. The ideal cross sum plus the ideal tilt contribution is $\beta(\alpha)$.

Choose $0<t\le1/4$. When $r_j<t$, compare the actual tilt $\alpha_e$ with $\alpha_e-t^2\ge0$. The trial deficit is nonnegative, $\beta'(\alpha_e)=\cos(2\theta_e)$, $1-\cos(2\theta_e)\le2t^2$, and $\beta''$ is bounded. Subtraction yields
\[
 2t^2p_j\le\Delta_e(\alpha_e)+O(M_e+t^4P),\qquad
 \sum_{r_j<t}p_j=O(\varepsilon/t^2+t^2).
\]
Here $\sum_e P\le2$. On these edges choose both transport unitaries to be identities and $Q_j=0$. The route error on the edge is at most $\sqrt{p_j}+t\sqrt{p_{j-1}}$ and the consistency error is $\sqrt{p_j}$. If the first edge is small, use its Bob activity projection at setting zero for $Q_0$. Its error is at most $\sqrt{M_e}+\sqrt{p_1}$. Elsewhere keep the original cutoffs and edge maps. Thus $\sum Q_j\le17I$ and, by~\eqref{eq:summed-edge-budget} and Corollary~\ref{cor:weighted-original-edge},
\[
 \delta+\|b\|_2\le C(t+t^{-8}\sqrt\varepsilon).
\]
The total route error is at most $\kappa_c\|b\|_2$. Lemma~\ref{lem:countable-bounded-polar} and the same dilation leakage bound as before prove the assertion with $t=\varepsilon^{1/18}$ for sufficiently small positive $\varepsilon$. For larger errors increase the absolute constant. The zero case is exact, and Theorem~\ref{thm:simultaneous-original-bob-measurement} gives the final improvement.
\end{proof}

\subsection{Robust tests for power-law Schmidt coefficients}

\begin{theorem}\label{thm:binary-tree}
For each $p>1/2$ the normalized spectrum $c_j\propto(j+1)^{-p}$ has a bounded-coefficient Bell self-test with four Alice questions and six Bob questions, with state and individual Alice computational effect errors at most $C_p\sqrt\varepsilon$. The same constant works for every normalized finite truncation. The exponent is optimal for each entangled target.
\end{theorem}
\begin{proof}
Index the vertices by $i=j+1\ge1$ and join $i$ to $2i$ and $2i+1$. Color the edges with three colors by giving the two children the colors unused by the incoming edge. Each color is a matching. Use Alice's common computational question and one further question per color, and two Bob questions per color. Apply the same completed coefficients to each oriented parent-child edge, representing the marginal by one fixed question pair. Unmatched labels are singletons. Each answer meets at most three edges. Hence coefficients are bounded, the countable sums converge absolutely by the same incidence estimate, and each summand is nonnegative. The ideal direct sums attain zero.

All child-to-parent ratios belong to $[3^{-p},2^{-p}]$. Use the incoming negative cutoff at every nonroot, and one outgoing positive cutoff at the root. The three matchings give $\sum Q_j\le24I$. The edge estimates give $\delta+\|b\|_2\le C'_p\sqrt\varepsilon$. Compose transport along the unique route to the root. On vertex errors the operator taking a parent entry to both children multiplied by their respective ratios has norm at most $2^{1/2-p}$, by summing squares over disjoint child pairs. The accumulated route error is therefore at most
$\|b\|_2/(1-2^{1/2-p})$ by a geometric series. Apply Lemma~\ref{lem:countable-bounded-polar} and pass back from the dilation. Truncation only deletes children. The flagged product mixture used in Proposition~\ref{prop:universal-square-root-sharpness} gives optimality, since the payoff is bounded and the largest Schmidt coefficient is strictly below one.
\end{proof}

\begin{theorem}[Tail criterion for the tree score]\label{thm:tree-tail}
Let $a_i=c_{i-1}$ for $i\ge1$ be positive and nonincreasing, with
$\sum a_i^2=1$. On the same binary tree, use the tilted test with
the corresponding endpoint ratio on each edge. Uniform robustness
of joint extraction of the state and the individual original Alice
computational effects is equivalent to
\[
 C=\sup_{n\ge1}\frac{T(n)}{na_n^2}<\infty,\qquad
 T(n)=\sum_{i\ge n}a_i^2 .
\]
When this holds the error is $O_C(\varepsilon^{1/18})$.
If also $\rho=\inf_{i\ge1}a_{2i+1}/a_i>0$, the error is
$O_{C,\rho}(\sqrt\varepsilon)$. These bounds hold uniformly for
the normalized finite truncations.
\end{theorem}
\begin{proof}
Let $S$ carry each vertex entry to both children, multiplying by
the respective child-to-parent ratios. Descendants at fixed depth
of distinct vertices are disjoint. For $k\ge1$,
\[
 \|S^k\|^2
 =\sup_i\sum_{j=2^ki}^{2^k(i+1)-1}a_j^2/a_i^2
 \le\sup_i 2^k a_{2^ki}^2/a_i^2
 \le\sup_i 2T(2^{k-1}i)/(ia_i^2).
\]
The last bound sums over the preceding block of length $2^{k-1}i$.
Since $T(2i)\le 2Ci a_{2i}^2\le2C(T(i)-T(2i))$, we obtain
$\|S^k\|^2\le2C(2C/(1+2C))^{k-1}$. Thus the sum of the norms
of all powers is bounded in terms of $C$, also after pruning.
This proves the required route estimate, by summing the transported
edge errors as in Theorem~\ref{thm:binary-tree}. If $\rho>0$ the
edge estimates finish the proof.

In general apply the trial tilt comparison of
Theorem~\ref{thm:path-criterion} on each edge of ratio below $t$.
Every vertex occurs at most three times, so the sum of the endpoint
masses over edges is at most three. The sum of the child masses on
the small-ratio edges is again $O(\varepsilon/t^2+t^2)$.
At these children use the zero cutoff and identity transports.
At the root select one outgoing edge and use its positive cutoff
or, if small, its Bob activity projection. Then $\sum Q_i\le25I$
and $\delta+\|b\|_2=O(t+t^{-8}\sqrt\varepsilon)$.
Choosing $t=\varepsilon^{1/18}$ and applying
Lemma~\ref{lem:countable-bounded-polar} gives the result, with
the same passage to original effects. For rank one the conclusion
is immediate. At zero error use the exact edge identities.

For necessity, suppose $T(n)/(na_n^2)$ is unbounded and choose
$n\ge2$ along a sequence where it tends to infinity. Keep the ideal
measurements but condition the ideal state on labels $i\ge n$.
Edges with both endpoints on one side of this cut have zero
deficit, by homogeneity on their active space. Each crossing edge
has just its child $j$ active and costs at most a constant times
$a_j^2/T(n)$ by the bounded edge coefficients. All such children
lie in $[n,2n)$, so the total deficit is $O(na_n^2/T(n))$.
Yet the root effect annihilates the state. Its extracted vector
has error $a_1>0$ under every isometry. This proves necessity
already for that one effect. It leaves the state-only question
separate when the tail condition fails.
\end{proof}

\section{Optimal dependence on the geometric parameter}
\label{sec:sharp-geometric-parameter}

\begin{lemma}[Local extraction between geometric states]
\label{lem:geometric-extraction-overlap}
Let $0<q<1$ and $0\leq r\leq q$, and put
\[
 \psi_t=\sqrt{1-t^2}\sum_{j\geq0}t^j\lvert jj\rangle,
 \qquad
 \nu(r,q)=\frac{\sqrt{(1-r^2)(1-q^2)}}{1-rq}.
\]
The convention at $t=0$ is $\psi_0=\lvert00\rangle$.
For all local isometries and all unit junk vectors,
\[
 |\langle W_AW_B\psi_r,\psi_q\otimes\zeta\rangle|
 \leq\nu(r,q).
\]
Equality is attained with the original Schmidt bases and product junk.
Consequently the least vector extraction error is exactly
$\sqrt{2-2\nu(r,q)}$, and the greatest target fidelity under
arbitrary product local channels is exactly $\nu(r,q)^2$.
\end{lemma}

\begin{proof}
Write $p_i=(1-r^2)r^{2i}$ and $t_i=(1-q^2)q^{2i}$. If the
Schmidt probabilities of $\zeta$ are $z_j$, let $\mu$ be the
decreasing rearrangement of all products $t_i z_j$. For every
integer $k\geq1$,
\begin{equation}
 \sum_{i<k}\mu_i\leq\sum_{i<k}t_i.
 \label{eq:geometric-product-majorization}
\end{equation}
Indeed, in any selection of $k$ products, let
$a_i=\sum_{j:(i,j)\text{ selected}}z_j$. Then $0\leq a_i\leq1$
and $\sum_i a_i\leq k$. Since $t_i$ decreases, the selected sum
$\sum_i t_i a_i$ is at most the sum of the first $k$ terms of $t$.
Taking the largest products proves the claim. Both probability
sequences have total mass one; thus $\mu$ is majorized by $t$.

The Schmidt overlap inequality bounds the displayed inner product
by $\sum_i\sqrt{p_i\mu_i}$. The concavity inequality for the
square root, applied at the strictly positive $t_i$, gives
\[
 \sum_i\sqrt{p_i\mu_i}
 \leq \sum_i\sqrt{p_it_i}
       +\frac12\sum_i w_i(\mu_i-t_i),\qquad
 w_i=\sqrt{\frac{p_i}{t_i}}.
\]
For $r<q$ the weights
\[
 w_i=\sqrt{\frac{1-r^2}{1-q^2}}\left(\frac rq\right)^i
\]
are bounded, nonnegative and decreasing.
For $r=0$ use this formula with $w_i=0$ for $i>0$.
Summation by parts and~\eqref{eq:geometric-product-majorization}
give $\sum_iw_i(\mu_i-t_i)\leq0$. To justify the infinite sum,
apply the identity to the first $n$ terms and let $n$ tend to
infinity. The terminal term tends to zero, and the weighted series
converges absolutely because $w$ is bounded and both distributions
are summable. If $r=q$, the weights are constant and the same sum
is zero. It follows that the overlap is at most
\[
 \sum_i\sqrt{p_it_i}
 =\sqrt{(1-r^2)(1-q^2)}\sum_{i\geq0}(rq)^i
 =\nu(r,q).
\]
The Schmidt overlap inequality itself follows from the
singular-value trace inequality for the Hilbert--Schmidt coefficient
operators, followed by finite-rank approximation. Original bases
and product junk attain the bound.

For product local channels, retain the local Stinespring environments
as junk. The fidelity with the pure target is the supremum of the
squared overlap over unit junk vectors. The same bound applies, and
the identity channels attain it.
\end{proof}

We state the parameter estimate in a form that applies directly to
the Bell functional under consideration. Suppose its ideal
measurements, when used on a normalized Schmidt-diagonal vector
$\psi_a=\sum_{j\geq0}a_j\lvert jj\rangle$, have deficit
\begin{equation}
 \mathcal D_q(\psi_a)=g_q\sum_{j\geq1}|a_j-qa_{j-1}|^2,
 \qquad g_q=\frac4{\sqrt{1+6q^2+q^4}}.
 \label{eq:geometric-diagonal-energy-assumption}
\end{equation}
This is the quadratic form of the ideal tilted deficit on the
overlapping even and odd pairs. On each active diagonal pair its
matrix is $g_q\left(\begin{smallmatrix}q^2&-q\\-q&1\end{smallmatrix}\right)$.
Inactive completed pairs contribute zero, and all flag and connector
discrepancies vanish on diagonal vectors. This verifies
\eqref{eq:geometric-diagonal-energy-assumption} for both the
countable path construction and the finite-alphabet construction
with these same pairs.

For a Bell functional $\mathcal D_q$, let $\omega_q(\varepsilon)$
be the supremum, over strategies of deficit at most $\varepsilon$,
of the least local-isometric vector extraction error from $\psi_q$,
with an arbitrary purification left untouched.

\begin{theorem}[Sharp geometric-parameter dependence]
\label{thm:sharp-geometric-parameter}
For a Bell family satisfying
\eqref{eq:geometric-diagonal-energy-assumption}, any constant $K_q$
in a universal bound $K_q\sqrt{\mathcal D_q}$ must satisfy
\[
 K_q\geq
 \frac{(1+6q^2+q^4)^{1/4}}{2(1-q^2)}.
\]
Uniformly for $1/2\leq q<1$ and $\varepsilon\geq0$,
\[
 \omega_q(\varepsilon)\geq
 \frac16\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}.
\]
If the family also has a universal state estimate
$Aq^{-8}(1-q)^{-1}\sqrt{\mathcal D_q}$ for a constant $A\geq1$,
then on this same parameter range
\[
 \frac16\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}
 \leq\omega_q(\varepsilon)
 \leq256A\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}.
\]
The constants are independent of $q$ and $\varepsilon$.
\end{theorem}

\begin{proof}
Use the ideal $q$ measurements on $\psi_r$, where $0\leq r<q$.
The deficit identity gives
\[
 \mathcal D_q(\psi_r)
 =g_q(q-r)^2\sum_{j\geq1}(1-r^2)r^{2j-2}
 =g_q(q-r)^2.
\]
By the preceding lemma and the identity
\[
 1-\nu(r,q)^2=\frac{(q-r)^2}{(1-rq)^2},
\]
every extraction has vector error at least $(q-r)/(1-rq)$.
Here we used $2-2\nu\geq1-\nu^2$ for $0\leq\nu\leq1$.
Dividing by the square root of the deficit and letting $r$ tend
to $q$ proves the first assertion.

For the uniform lower bound put $u=1-q$ and $r=q-t$, with
$0\leq t\leq u$. This is an allowed nonnegative $r$ when
$q\geq1/2$. The witness has deficit $g_qt^2$ and extraction error
at least
\[
 \frac{t}{1-q^2+qt}\geq\frac{t}{3u}.
\]
If $\varepsilon\leq g_qu^2$, take $t=\sqrt{\varepsilon/g_q}$.
Since $g_q\leq4$, the resulting error is at least
$\sqrt\varepsilon/(6u)$. If $\varepsilon\geq g_qu^2$, take
$t=u$; the error is at least $1/3$. These two cases imply the
displayed lower bound.

For the upper bound, $q^{-8}\leq256$ on the stated interval.
Use the assumed self-testing estimate when
$\sqrt\varepsilon/(1-q)\leq1$, and otherwise use the bound two
on the distance between unit vectors. Since $256A\geq2$, the
claimed upper bound follows.
\end{proof}

The two-sided estimate identifies the complete order of the
extraction modulus in the high-squeezing range. It imposes no energy
assumption on the unknown strategy. The lower witnesses use the
original ideal measurements and a geometric pure state with a
smaller parameter.

\begin{corollary}[The sharp geometric modulus for the countable path test]
\label{cor:path-sharp-geometric-modulus}
For the geometric member $F_q$ of the countable path family, uniformly
for $1/2\leq q<1$ and $\varepsilon\geq0$,
\[
 \frac16\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}
 \leq\omega_q(\varepsilon)
 \leq7680000\min\left\{1,\frac{\sqrt\varepsilon}{1-q}\right\}.
\]
Any universal coefficient $K_q$ in a square-root state bound also
satisfies
\[
 K_q\geq\frac{(1+6q^2+q^4)^{1/4}}{2(1-q^2)}.
\]
\end{corollary}

\begin{proof}
The diagonal energy identity is
Lemma~\ref{lem:path-bell-dirichlet-form} with every ratio equal to
$q$. The uniform geometric upper bound has $A=3\cdot10^4$ in
Theorem~\ref{thm:sharp-geometric-parameter}. Substitution gives
$256A=7680000$, and its lower bound applies without any change.
\end{proof}

\section{The exact classical bound}
\label{sec:universal-exact-classical-bound}

Retain the sorted, strictly positive Schmidt coefficients and the path
functional $F_c$ of \eqref{eq:universal-bell-deficit}.  For the first
edge $e_0=(0,1)$, define
\[
 b_c=\beta_{e_0}-\alpha_{e_0}-2.
\]
Here $0\leq\alpha_e<2$ and
$\beta_e=\sqrt{8+2\alpha_e^2}$ for every edge.  Thus $b_c$ is determined
by the ratio $c_1/c_0$.

\begin{theorem}[Exact classical bound]
\label{thm:universal-exact-classical-bound}
For every finite Schmidt rank $d\geq2$, the minimum of $F_c$ over the
local correlation polytope is exactly
\begin{equation}\label{eq:universal-exact-classical-bound}
 \min_{p\mathrm{\ local}}F_c(p)=b_c
       =\beta_{(0,1)}-\alpha_{(0,1)}-2>0.
\end{equation}
Consequently, the bounded-payoff game of
Corollary~\ref{cor:universal-correlation-and-game} has the exact values
\begin{equation}\label{eq:universal-exact-game-values}
 \omega_{\mathrm q}=\frac12,
 \qquad
 \omega_{\mathrm c}=\frac12-\frac{b_c}{224}.
\end{equation}
The deterministic strategy which answers $0$ to every question attains
the classical optimum.
\end{theorem}

\begin{proof}
For $0\leq\alpha<2$ and $\beta=\sqrt{8+2\alpha^2}$, put
\[
 \delta^-(\alpha)=\beta-\alpha-2,
 \qquad
 \delta^+(\alpha)=\beta+\alpha-2.
\]
These numbers satisfy
\begin{equation}\label{eq:universal-classical-edge-gap-bounds}
 0<\delta^-(\alpha)\leq2\sqrt2-2<1,
 \qquad
 \delta^+(\alpha)\geq2\sqrt2-2.
\end{equation}
Indeed,
$\beta^2-(\alpha+2)^2=(\alpha-2)^2>0$, which proves the first strict
inequality.  The derivative of $\delta^-$ is
$2\alpha/\sqrt{8+2\alpha^2}-1<0$ for $\alpha<2$, so its maximum is
$\delta^-(0)=2\sqrt2-2$.  The bound for $\delta^+$ follows from
$\beta\geq2\sqrt2$ and $\alpha\geq0$.

Since $F_c$ is linear, it is enough to consider deterministic local
responses.  Write $j$ for Alice's answer to question zero.  Each
$M_e$ is a sum of four squared differences of binary flags, and hence
is a nonnegative integer.  Also $\Delta_e\geq0$ for every deterministic
local strategy, by Lemma~\ref{lem:universal-bell-positivity}.  If any
flag mismatch occurs, then
\[
 F_c\geq\sum_eM_e\geq1>b_c.
\]

It remains to treat strategies with $M_e=0$ for every edge.  On a
fixed edge, the four equalities of Alice's and Bob's flags imply that
all four local response flags agree.  One of them is Alice's
question-zero flag $f_e(j)$.  Consequently the active edges are exactly
the edges containing $j$.  On any other edge, all answers are outside
the edge, so the completed reflections are the specified auxiliary
reflections, and the defining coefficients give $\Delta_e=0$.

On an active edge every local answer lies at one of its endpoints.
Let $a_0,a_1,b_0,b_1\in\{-1,1\}$ be the corresponding signed answers;
then $a_0=t_e(j)$.  Expanding the definition of the completed deficit
and using the ideal tilted-CHSH value gives
\begin{equation}\label{eq:universal-active-deterministic-deficit}
 \Delta_e
 =\beta_e-\alpha_e t_e(j)
     -\{a_0(b_0+b_1)+a_1(b_0-b_1)\}
 \geq\beta_e-\alpha_e t_e(j)-2.
\end{equation}
The last inequality is the deterministic CHSH bound: exactly one of
$b_0+b_1$ and $b_0-b_1$ is zero, while the other has absolute value two.

If $j=0$, only the first edge is active, its sign is $t_{e_0}(0)=1$,
and \eqref{eq:universal-active-deterministic-deficit} gives $F_c\geq b_c$.
If $j>0$, the edge $(j-1,j)$ is active with sign $-1$, so it contributes
at least
\[
 \delta^+(\alpha_{(j-1,j)})\geq2\sqrt2-2\geq b_c.
\]
Any further edge contributes a nonnegative deficit.  This proves
$F_c\geq b_c$ for every deterministic strategy and therefore for every
local correlation.

Finally, let both parties answer zero to every question.  All flags
agree; the first edge is the only active edge; and its four signed
answers are $+1$.  Its CHSH value is two, so its deficit is exactly
$\beta_{e_0}-\alpha_{e_0}-2$.  Thus the lower bound is attained.
The game acceptance probability is $1/2-F_c/224$, so the attained
quantum minimum zero and the attained classical minimum $b_c$ give
\eqref{eq:universal-exact-game-values}.
\end{proof}

For the spectrum $c=(8,4,2,1)/\sqrt{85}$, every path edge has
$\alpha_e=6/\sqrt{41}$ and $\beta_e=20/\sqrt{41}$.  Therefore
\[
 b_c=\frac{14}{\sqrt{41}}-2,
 \qquad
 \omega_{\mathrm c}=\frac{57}{112}-\frac{\sqrt{41}}{656}.
\]
Of the $4^7=16384$ deterministic strategies, $32$ attain the minimum.
Indeed equality forces Alice's answer to question zero to be $0$.
The active edge allows two signs for her second observable and two
choices of Bob's signs for each. For the unused matching each of
the three answers can be either unmatched endpoint. This gives
$2\cdot2\cdot2^3=32$.

\section{Countably many outcomes and separable states}
\label{sec:countable-classical-bound}

\begin{corollary}[Exact classical bound with countably many outcomes]
\label{cor:countable-exact-classical-bound}
Let $(c_j)_{j\geq0}$ be a nonincreasing sequence of strictly positive
numbers with $\sum_jc_j^2=1$.  Define the path functional $F_c$ on
the answer set $\mathbb N_0$ by the same coefficient formulas and the
same three Alice and four Bob questions as in
\eqref{eq:universal-bell-deficit}.  Its exact classical minimum is
\[
 \inf_{p\mathrm{\ local}}F_c(p)
  =\beta_{(0,1)}-\alpha_{(0,1)}-2=b_c>0,
\]
and constant-zero answers attain the infimum.  Its bounded-payoff game
has the exact values
\[
 \omega_{\mathrm q}=\frac12,
 \qquad \omega_{\mathrm c}=\frac12-\frac{b_c}{224}.
\]
These classical statements require no uniform lower bound on the
adjacent Schmidt ratios.
\end{corollary}

\begin{proof}
Each fixed coefficient at a question and answer pair receives cross
and mismatch contributions only from edges in its matching that meet
one of the two answers, and receives marginal contributions only from
edges that meet Alice's answer.  There are at most two edges of each
relevant kind.  Thus the infinite coefficient array is defined by
finite sums at every entry.  Its bounds are the same as in
Lemma~\ref{lem:universal-bell-positivity}: absolute value at most $14$
at question pair $(0,0)$ and at most $6$ at each of the other seven
used question pairs.  The same bounds hold for every partial sum over
edges.  Consequently
\begin{equation}\label{eq:countable-bell-absolute-bound}
 |F_c(p)|\leq56
\end{equation}
for every normalized correlation, and dominated convergence identifies
the coefficient functional with the limit of its finite edge sums.

A deterministic response specifies just seven labels, one for each
question.  Only edges incident with at least one of these labels can
contribute.  In particular, its edge sum is finite.  The proof of
Theorem~\ref{thm:universal-exact-classical-bound} now applies verbatim:
a nonzero flag mismatch contributes at least one; with every mismatch
zero, only edges incident with Alice's question-zero answer are active;
and the left incident edge has the positive-sign gap $\delta^+$ unless
that answer is zero.  Hence every deterministic response has
$F_c\geq b_c$, with equality for constant-zero responses.

For completeness, arbitrary local responses admit the same
deterministic reduction with countable answers.  Conditional on the
shared variable, sample one answer for each of the finitely many local
questions according to that question's local response law.  The
resulting distribution on the seven-answer tuples reproduces every
conditional joint response distribution.  Integrate over the shared
variable to obtain a probability measure on deterministic responses.
The bound \eqref{eq:countable-bell-absolute-bound} permits interchange
with the Bell functional, so the deterministic lower bound also holds
for every local correlation.

Every completed edge deficit is nonnegative for quantum correlations.
Passing to the limit of partial edge sums therefore gives $F_c\geq0$.
On the target $\sum_{j\geq0}c_j|jj\rangle$, the countable direct sums
of the specified two-dimensional measurements give zero on every
edge, and hence $F_c=0$.  The game conversion remains
$\omega(p)=1/2-F_c(p)/224$, which proves the asserted exact values.
\end{proof}

\begin{corollary}[Separable-state bound]
\label{cor:universal-separable-state-bound}
For finite or countably infinite answer sets as above, arbitrary local
POVMs on any separable bipartite state satisfy
\begin{equation}\label{eq:universal-separable-state-bound}
 F_c(p)\geq b_c.
\end{equation}
Here a separable density operator means a trace-norm limit of finite
convex combinations of product density operators on the two local
Hilbert spaces.  Thus any observed value $F_c<b_c$ certifies
entanglement, and the largest separable-state acceptance probability
in the associated game is exactly $1/2-b_c/224$.
\end{corollary}

\begin{proof}
Product states give product response probabilities, so their
correlations are local.  Finite convex combinations of product states
therefore satisfy the exact classical lower bound.

Fix the local POVMs.  For each used question pair, the tensor products
of the local effects form a joint POVM.  Integrating its bounded real
coefficient function gives a bounded self-adjoint operator of norm at
most $14$ for question pair $(0,0)$ and at most $6$ for each of the
other seven pairs.  For countably many outcomes, this integration is
the weak operator limit of the bounded POVM sums.  Their sum is the
Bell operator $B_c$, and
\[
 \|B_c\|\leq56,
 \qquad F_c(p_\sigma)=\operatorname{Tr}(\sigma B_c).
\]
It follows that
\[
 |F_c(p_\sigma)-F_c(p_\tau)|
       \leq56\|\sigma-\tau\|_1.
\]
The lower bound passes to the trace-norm closure of the finite convex
combinations of product density operators.  A product state with
deterministic constant-zero POVMs attains the bound, which also gives
the asserted exact separable value of the game.
\end{proof}

\section{Schmidt rank required for a geometric target}

Fix $0<q<1$, and let $F_q$ be the countable-answer Bell deficit for
\[
 \psi_q=\sqrt{1-q^2}\sum_{j\geq0}q^j\lvert jj\rangle.
\]
Put $C_q=3\cdot10^4q^{-8}(1-q)^{-1}$.

\begin{proposition}[Exponential dependence on Schmidt rank]
\label{prop:geometric-rank-deficit}
Every strategy whose shared state has Schmidt number at most $R$
satisfies
\[
 F_q\geq C_q^{-2}q^{2R}.
\]
Conversely, a pure state of Schmidt rank $R$ and the ideal
countable-outcome measurements attain
\[
 F_q=
 \frac{4(1-q^2)q^{2R}}
 {\sqrt{1+6q^2+q^4}\,(1-q^{2R})}.
\]
Consequently the smallest possible Bell deficit at Schmidt rank at
most $R$ is $\Theta_q(q^{2R})$ as $R\to\infty$.
The same order holds when one minimizes over strategies of local
Hilbert-space dimension at most $R$, allowing arbitrary POVMs.
\end{proposition}

\begin{proof}
Local channels preserve Schmidt number. The largest possible squared
overlap of $\psi_q$ with a state of Schmidt number at most $R$ is
\[
 \sum_{j=0}^{R-1}(1-q^2)q^{2j}=1-q^{2R}.
\]
For a pure state this is the best rank-$R$ approximation bound for
the diagonal Schmidt coefficient matrix; convexity and trace-norm
continuity give the statement for mixed states of Schmidt number at
most $R$. Therefore every pair of local extraction isometries has
purification-vector error at least $q^R$ from $\psi_q$ tensored with
any unit junk vector. The upper estimate $C_q\sqrt{F_q}$ from the
preceding theorem implies the lower bound.

For the converse, use the normalized finite-rank vector
\[
 \psi_{q,R}=
 \sqrt{\frac{1-q^2}{1-q^{2R}}}
       \sum_{j=0}^{R-1}q^j\lvert jj\rangle
\]
on the full countable local Hilbert spaces, with the ideal
measurements for the infinite target. An unused local basis vector
does not contribute to the state's Schmidt rank, so these are
admissible rank-$R$ strategies. Every edge wholly below the cutoff
has the correct coefficient ratio and zero deficit. Every edge
strictly above the cutoff is inactive. All flag mismatches vanish.
Only edge $(R-1,R)$ contributes.

Write $\theta=\arctan q$, $s=2q/(1+q^2)$,
$c=(1-q^2)/(1+q^2)$, and $h=\sqrt{1+s^2}$. Its active component is
the product vector at the lower endpoint, with weight
\[
 w=\frac{(1-q^2)q^{2R-2}}{1-q^{2R}}.
\]
On this vector the tilted expression has expectation
$\alpha+2/h$, with $\alpha=2c/h$ and $\beta=4/h$.
The active deficit is therefore
\[
 w(\beta-\alpha-2/h)
 =w\frac{2(1-c)}h
 =\frac{4(1-q^2)q^{2R}}
        {(1+q^2)h(1-q^{2R})}.
\]
Since $(1+q^2)h=\sqrt{1+6q^2+q^4}$, this is the stated expression.
Finally, compress each ideal projective measurement to the span of
$\lvert0\rangle,\ldots,\lvert R-1\rangle$. Its compressed effects
form a POVM on an $R$-dimensional space and preserve every probability
on $\psi_{q,R}$. At most $R+1$ effects per question are nonzero.
Thus the same upper construction uses local dimension $R$, while
the Schmidt-number lower bound also applies to local dimension $R$.
\end{proof}

In particular, a small observed deficit certifies
\[
 R\geq\frac{\log(1/(C_q^2F_q))}{2\log(1/q)}
\]
whenever the right side is positive. The matching upper construction
shows that the logarithmic dependence on inverse deficit is sharp
for this fixed target. The Bell game attains its optimum on the
infinite-rank target, while finite Schmidt ranks approach that value
at the explicit exponential rate above.

\begin{corollary}[Exact leading order of the required dimension]
\label{cor:geometric-dimension-leading-term}
Fix $0<q<1$. Let $R_q(\varepsilon)$ be the least Schmidt number
of any strategy with $F_q\leq\varepsilon$, and let
$d_q(\varepsilon)$ be the least $R$ for which such a strategy has
both local Hilbert-space dimensions at most $R$, allowing POVMs.
Then, as $\varepsilon\downarrow0$,
\[
 R_q(\varepsilon)
   =\frac{\log(1/\varepsilon)}{2\log(1/q)}+O_q(1),
 \qquad
 d_q(\varepsilon)
   =\frac{\log(1/\varepsilon)}{2\log(1/q)}+O_q(1).
\]
More explicitly, with $C_q=3\cdot10^4q^{-8}(1-q)^{-1}$ and
$g_q=4/\sqrt{1+6q^2+q^4}$, both quantities are at least
\[
 \frac{\log(1/\varepsilon)-2\log C_q}{2\log(1/q)}
\]
and at most
\[
 \max\left\{1,
    \left\lceil\frac{\log(g_q/\varepsilon)}{2\log(1/q)}
    \right\rceil\right\}.
\]
\end{corollary}

\begin{proof}
Proposition~\ref{prop:geometric-rank-deficit} bounds every
rank-$R$ deficit below by $C_q^{-2}q^{2R}$, which gives the lower
bound after taking logarithms. Its explicit $R$-dimensional upper
construction has deficit
\[
 g_q\frac{(1-q^2)q^{2R}}{1-q^{2R}}
 \leq g_qq^{2R}\qquad(R\geq1).
\]
Choosing the stated integer $R$ gives a strategy with deficit at
most $\varepsilon$. This proves both upper bounds, and their
difference from the common displayed leading term is bounded
independently of $\varepsilon$.
\end{proof}

\section{Private outcomes and distillable entanglement}
\label{sec:universal-operational-consequences}

The preceding isometries leave an arbitrary purifying system untouched.
This gives operational statements for the original shared state and
Alice's original question-zero measurement. All logarithms in this
section have base two, and trace distance means
$T(\omega,\tau)=\tfrac12\|\omega-\tau\|_1$. For a
classical--quantum state, including a countable classical alphabet,
we use the operational convention
$H_{\min}(J\mid E)=-\log p_{\mathrm{guess}}(J\mid E)$.

\begin{proposition}[A private outcome with the target distribution]
\label{prop:universal-private-outcome}
Let $\eta$ be any of the proved state-error bounds obtained using the
exact Alice partition, including the finite-rank or countable-rank
bounds. Let $J$ be the classical outcome of Alice's original
question-zero POVM, and let $E$ be an arbitrary purifying system.
There is a state $\zeta_E$ such that the original classical--quantum
state satisfies
\[
 T\left(\omega_{JE},
       \sum_jc_j^2|j\rangle\langle j|\otimes\zeta_E\right)
 \leq\eta.
\]
Consequently Eve's optimal probability of guessing $J$ obeys
\[
 p_{\mathrm{guess}}(J\mid E)
 \leq\min\{1,c_0^2+\eta\},
 \qquad
 H_{\min}(J\mid E)
 \geq-\log\min\{1,c_0^2+\eta\}.
\]
These estimates hold for finite or countable outcome sets.
\end{proposition}

\begin{proof}
First consider the common local projective dilation used in the
extraction proof. Its Alice question-zero projections are denoted by
$P_j$. The constructed Alice isometry is the exact analysis map
$W_A=\sum_j|j\rangle\otimes U_jP_j$, and therefore
\[
 W_AP_j=(|j\rangle\langle j|\otimes I)W_A.
\]
Thus measuring the extracted Alice label, discarding both extracted
quantum systems and both local junk systems, and keeping $E$, produces
exactly the original classical--quantum state $\omega_{JE}$. Naimark
dilation preserves this state, since its unnormalized conditional
states on $E$ are determined by the original POVM effects.

The extracted purification is within vector norm $\eta$ of
$\psi_c\otimes\zeta$. The trace distance of their rank-one density
operators is at most $\eta$. Apply the preceding measurement and
discarding channel to both. Trace-distance contractivity gives the
asserted bound, with $\zeta_E$ the marginal of $\zeta$. All these
channels are well-defined on trace-class operators for countable
outcome sets.

For any guessing POVM $(N_j)_j$ on $E$, success is the expectation of
the effect $\sum_j|j\rangle\langle j|\otimes N_j$. Its expectation
changes by at most $\eta$ under the displayed trace-distance bound.
On the product state it is
$\sum_jc_j^2\operatorname{tr}(N_j\zeta_E)\leq c_0^2$.
Taking the supremum over guessing measurements proves the probability
bound. The stated conditional min-entropy bound follows from its
guessing-probability characterization for classical--quantum states.
\end{proof}

\begin{proposition}[Distillation from the original shared state]
\label{prop:universal-two-way-directions-distillation}
Suppose the target has finite Schmidt rank $d\geq2$, and let
$0\leq\eta\leq1/2$ be a proved state-error bound. Write
\[
 H(c^2)=-\sum_{j=0}^{d-1}c_j^2\log c_j^2,
 \qquad
 h_2(t)=-t\log t-(1-t)\log(1-t).
\]
Both one-way distillable entanglements of the original shared state
$\omega_{AB}$ satisfy
\[
 \min\{D_{\longrightarrow}(\omega_{AB}),
          D_{\longleftarrow}(\omega_{AB})\}
 \geq\left[H(c^2)-3\eta\log d-2h_2(\eta)\right]_+,
\]
where $[u]_+=\max\{u,0\}$ and rates are measured in ebits per copy.
No dimension or entropy assumption is imposed on the original local
systems or on the discarded junk.
\end{proposition}

\begin{proof}
Apply the local extraction channels and discard the local junk. The
result is a state $\sigma_{A'B'}$ on $\mathbb C^d\otimes\mathbb C^d$
whose trace distance from $|\psi_c\rangle\langle\psi_c|$ is at most
$\eta$. Audenaert's continuity bound~\cite{Audenaert2007}, applied to
each marginal and to the joint state, gives
\begin{align*}
 S(\sigma_{A'}),\ S(\sigma_{B'})
   &\geq H(c^2)-\eta\log(d-1)-h_2(\eta),\\
 S(\sigma_{A'B'})
   &\leq\eta\log(d^2-1)+h_2(\eta).
\end{align*}
The right sides remain valid when the actual trace distance is smaller
than $\eta$, since the continuity expression is increasing on
$[0,1/2]$. Therefore either coherent information is at least
$H(c^2)-3\eta\log d-2h_2(\eta)$. The one-way hashing
inequality~\cite[Theorem~10]{DevetakWinter2005}, applied in each
direction, gives this lower bound for the corresponding distillation
rate of $\sigma_{A'B'}$. The extraction channels are deterministic
local preprocessing and can be applied independently to each copy
of $\omega_{AB}$. Hence both lower bounds hold per copy of the
original state. Entanglement rates are nonnegative, which permits
the positive part.
\end{proof}

For the maximally entangled target, the ideal private output contains
$\log d$ bits and the ideal distillation rate is $\log d$ ebits per
copy. For the infinite geometric target, the private-outcome bound
becomes $p_{\mathrm{guess}}(J\mid E)\leq\min\{1,1-q^2+\eta\}$.
The finite-dimensional entropy estimate above is used only for a
finite extracted target.

\section{Distillable entanglement without an energy assumption}
\label{sec:infinite-target-distillation}

All entropies in this section use logarithms to base two. Write
$h_2(t)=-t\log_2t-(1-t)\log_2(1-t)$, with the usual endpoint
convention. The two quantities $D_{\to}$ and $D_{\leftarrow}$
denote one-way distillable entanglement, in ebits per copy, in the
two communication directions.

\begin{theorem}[Finite-output distillation from an infinite target]
\label{thm:infinite-target-distillation}
Let $\rho$ be any bipartite state. Suppose local isometries applied
to a purification, leaving its purifying system untouched, give a
unit vector at distance at most $\eta\leq1/2$ from
\[
 \psi_c\otimes\zeta,\qquad
 \psi_c=\sum_{j\geq0}c_j\lvert jj\rangle,
 \quad c_j\geq0,\quad\sum_jc_j^2=1.
\]
For $R\geq1$, put
\[
 t_R=\sum_{j\geq R}c_j^2,
 \qquad
 H_R=-\sum_{j<R}\frac{c_j^2}{1-t_R}
                   \log_2\frac{c_j^2}{1-t_R},
\]
whenever $t_R<1$. Then both original one-way distillation rates
satisfy
\[
 D_{\to}(\rho),D_{\leftarrow}(\rho)
 \geq\left[(1-t_R)H_R
             -3\eta\log_2(R+1)-2h_2(\eta)\right]_+.
\]
The unknown state and its extracted registers need not satisfy an
energy bound or have finite entropy.
\end{theorem}

\begin{proof}
Discard the local junk registers after extraction. Contractivity
of trace distance and the inequality between pure-state trace
distance and vector distance give an extracted state $\sigma$ with
\[
 \tfrac12\|\sigma-|\psi_c\rangle\langle\psi_c|\|_1\leq\eta.
\]
Let $P_R=\sum_{j<R}|j\rangle\langle j|$, and let $|\perp\rangle$
be one new basis vector orthogonal to its range. On each extracted
register apply the local channel
\[
 \mathcal C_R(X)=P_RXP_R+
                   \operatorname{Tr}((I-P_R)X)|\perp\rangle\langle\perp|.
\]
The output dimension is $R+1$. On the ideal pure state the two
channels give
\[
 \tau_R=(1-t_R)|\psi_{c,R}\rangle\langle\psi_{c,R}|
           +t_R|\perp\perp\rangle\langle\perp\perp|,
 \quad
 \psi_{c,R}=(1-t_R)^{-1/2}\sum_{j<R}c_j|jj\rangle.
\]
The two summands have orthogonal local supports. Consequently
\[
 S((\tau_R)_A)=S((\tau_R)_B)=h_2(t_R)+(1-t_R)H_R,
 \qquad S(\tau_R)=h_2(t_R).
\]
The finite output $\sigma_R$ has trace distance at most
$\eta$ from $\tau_R$. Audenaert's entropy-continuity bound~\cite{Audenaert2007} in marginal dimension
$R+1$ and joint dimension $(R+1)^2$ therefore gives
\[
 S((\sigma_R)_B)-S(\sigma_R)
 \geq (1-t_R)H_R-3\eta\log_2(R+1)-2h_2(\eta).
\]
The same calculation holds with $A$ in place of $B$. These are
applications of finite-dimensional entropy continuity only; no
entropy of the original infinite-dimensional state occurs.
The one-way hashing inequality~\cite[Theorem~10]{DevetakWinter2005}
gives the stated lower bounds for
the two directions on $\sigma_R$. All preprocessing consisted of
local channels, so either distillation protocol can be applied to
the original state after those channels. Rates are nonnegative,
which accounts for the positive part.
\end{proof}

\begin{corollary}[A quantitative geometric-state bound]
\label{cor:geometric-infinite-distillation}
For $\psi_q=\sqrt{1-q^2}\sum_{j\geq0}q^j|jj\rangle$,
$0<q<1$, put
\[
 H(q)=-\log_2(1-q^2)
       -\frac{2q^2}{1-q^2}\log_2q.
\]
If $0<\eta\leq1/2$ is a proved extraction-error bound, define
\[
 R(q,\eta)=\left\lceil
              \frac{\log(1/\eta)}{-2\log q}\right\rceil.
\]
Then the original state satisfies
\[
 D_{\to}(\rho),D_{\leftarrow}(\rho)
 \geq\left[(1-\eta)H(q)
       -3\eta\log_2(R(q,\eta)+1)-3h_2(\eta)\right]_+.
\]
For zero extraction error, both rates are at least $H(q)$.
For every fixed $q$, the displayed positive-error bound tends to
$H(q)$ as $\eta$ tends to zero.
\end{corollary}

\begin{proof}
For a geometric distribution, $t_R=q^{2R}$, and the conditional
distribution on the tail is again the same geometric distribution.
The entropy decomposition thus gives
\[
 H(q)=h_2(t_R)+(1-t_R)H_R+t_RH(q),
 \qquad
 (1-t_R)H_R=(1-t_R)H(q)-h_2(t_R).
\]
Our choice of $R$ makes $t_R\leq\eta\leq1/2$. The binary entropy
increases on this interval, so the theorem gives the stated bound.
For fixed $q$, $R(q,\eta)=O_q(\log(1/\eta))$;
both $\eta\log(R+1)$ and $h_2(\eta)$ tend to zero. When
$\eta=0$, apply the theorem for every $R$ and let $R$ tend to
infinity.
\end{proof}

In particular, any proved Bell-to-vector estimate gives the
parameter $\eta$ in this corollary. The certification concerns both
directions of distillation of the original shared state and uses
finite-dimensional local preprocessing. It requires no assumption
that the physical realization consists of optical modes.

\begin{corollary}[Exact certification of the full target entropy]
\label{cor:exact-countable-target-distillation}
If the countable path test has zero deficit, then both one-way
distillable entanglements of the original shared state are at least
\[
 H(c^2)=-\sum_{j\geq0}c_j^2\log_2c_j^2,
\]
with the value $+\infty$ allowed. In particular, a target with
infinite Schmidt entropy certifies an unbounded distillation rate
at the exact optimal score.
\end{corollary}

\begin{proof}
The exact countable self-test provides zero-error local extraction.
Apply Theorem~\ref{thm:infinite-target-distillation} with $\eta=0$
and any finite cutoff $R$. Its lower bound is
\[
 (1-t_R)H_R
 =-\sum_{j<R}c_j^2\log_2c_j^2
      +(1-t_R)\log_2(1-t_R).
\]
The second term tends to zero, and the partial entropy sum tends
monotonically to $H(c^2)$, possibly infinitely. Taking the supremum
of these finite-output lower bounds proves the assertion. Every
finite rate strictly below this lower bound is achieved through
finite-dimensional local preprocessing followed by one-way hashing.
\end{proof}

\section{Algebraic identities and a four-dimensional example}

In the algebra of two involutions on each side, first commute Bob's
letters past Alice's and cancel adjacent equal letters. Each normal
word is a pair of alternating words. The twelve overlaps consist
of four cubes and eight words in which a square meets a commutation.
Both reductions agree in each case. Over the coefficient ring with
$a=\cos\theta$, $b=\sin\theta$, $s=2ab$, $c=a^2-b^2$ and $h^2=1+s^2$,
invert the denominators in the block identities. Reduction of the
two sums of squares, the raw-$Z$ identity, the weighted flip and
the bounded mirror gives zero coefficient by coefficient before
specializing the angle.

For $c=(8,4,2,1)/\sqrt{85}$ the $192$ coefficients of the
$12\times4\times4$ array and the seven ideal measurements give
a $16\times16$ deficit operator. To find its kernel, first use
the twelve squared flag differences. The three edge memberships
distinguish the four vertices, so their common kernel is spanned
by $|jj\rangle$, $0\le j\le3$. On this subspace each of the three
tilted deficits acts on two consecutive coordinates by
\[
 \frac1{\sqrt{41}}\begin{pmatrix}4&-8\\-8&16\end{pmatrix}.
\]
Indeed $s_e=4/5$, $\alpha_e=6/\sqrt{41}$ and $\beta_e=20/\sqrt{41}$.
Thus the quadratic form on $\sum_j u_j|jj\rangle$ is
\[
 \frac4{\sqrt{41}}\sum_{j=0}^2|u_j-2u_{j+1}|^2 .
\]
Its kernel is the line through the target. For a normalized
truncation only the last occupied coordinate contributes, giving
$4/\sqrt{41}$, $4/(5\sqrt{41})$ and $4/(21\sqrt{41})$ at ranks
$1,2,3$, respectively.

\subsection*{Open question}
Does every countable Schmidt spectrum admit a robust self-test by one bounded Bell functional with finitely many questions? The binary tree covers power laws. Its norm estimate reaches one at the limiting exponent $1/2$, leaving open, for example, coefficients proportional to $1/(\sqrt{j+2}\log(j+2))$.

\end{document}